\documentclass[11pt,a4paper,onecolumn]{article}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,geometry,graphicx,float}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{titlesec,caption,needspace}
\usepackage[unicode,hidelinks]{hyperref}
\renewcommand{\arraystretch}{1.20}
\renewcommand{\thesection}{\arabic{section}}
\renewcommand{\thesubsection}{\thesection.\arabic{subsection}}

\newtheoremstyle{enplain}
  {9pt plus 2pt minus 2pt}{8pt plus 2pt minus 2pt}
  {\normalfont}{}{\bfseries}{.}{0.8em}{}
\theoremstyle{enplain}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{lemma}{Lemma}
\newtheorem{applemma}{Lemma}[section]
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}
\newcommand{\AME}{\operatorname{AME}}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\rk}{\operatorname{rank}}

\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\pr}[1]{\ket{#1}\!\bra{#1}}

\newcommand{\ii}{\mathrm i}

\hypersetup{pdftitle={Existence and Algebraic Constructions of Absolutely Maximally Entangled States},pdfauthor={Xi Ge, Yajuan Zang, Zihong Tian},pdfsubject={Absolutely maximally entangled states}}

\allowdisplaybreaks[2]
\titleformat{\section}{\normalfont\Large\bfseries}{\thesection}{0.7em}{}
\titlespacing*{\section}{0pt}{12pt plus 3pt minus 2pt}{6pt}
\titleformat{\subsection}{\normalfont\large\bfseries}{\thesubsection}{0.7em}{}
\titlespacing*{\subsection}{0pt}{10pt plus 2pt minus 1pt}{5pt}
\titleformat{\paragraph}[block]{\normalfont\normalsize\bfseries}{}{0pt}{}
\titlespacing*{\paragraph}{0pt}{8pt}{3pt}
\AtBeginDocument{\setlength{\abovedisplayskip}{8pt plus 2pt minus 2pt}\setlength{\belowdisplayskip}{8pt plus 2pt minus 2pt}}
\begin{document}
\begin{center}
{\fontsize{19}{25}\selectfont\bfseries Existence and Algebraic Constructions of Absolutely Maximally Entangled States\par}
\vspace{7pt}
{\large Xi Ge\qquad Yajuan Zang\qquad Zihong Tian$^{*}$}\par
\vspace{5pt}
{\normalsize Hebei Normal University, Shijiazhuang 050024, China}\par
{\small $^{*}$Corresponding author: \href{mailto:tianzh68@163.com}{tianzh68@163.com}}\par
\vspace{4pt}{\small December 28, 2026}
\end{center}
\begin{quote}\normalsize
\setlength{\parindent}{0pt}\setlength{\parskip}{3pt}

\textbf{Abstract}\quad Absolutely maximally entangled (AME) states are important resources for quantum secret sharing and quantum error correction and are closely related to multipartite uniform states and maximum distance separable codes. We investigate their existence using finite-field evaluation codes, algebraic geometry codes, and graph encodings. For every even prime power $q$, we construct Hermitian self-dual maximum distance separable codes of length $2h$, $1\le h\le q-1$, establishing stabilizer $\AME(N,q)$ states for $2\le N\le2q-2$. We construct $\lfloor N/2\rfloor$-uniform states of rank at most $s$ for 63 parameter pairs $(N,s)$ and apply an established coupling theorem to obtain existence families in composite local dimensions. We prove that $\AME(15,d)$ exists for $d\in\{24,60,66\}$ or $71\le d\le209$, which, together with known results, covers all $d\ge71$ except $210$. We construct an eight-uniform mixed state of seventeen parties with local dimension 12 and rank 60, improving Pandya's constructive rank upper bound from 128 to 60 and establishing $\AME(17,d)$ for $d\in\{732,780,804,852\}$. In combination with other rank bounds, this reduces the sufficient existence threshold for seventeen parties from 1525 to 1291. All finite constructions are certified by exact computations.
\end{quote}
\vspace{8pt}

\section{Introduction}
Absolutely maximally entangled (AME) states are multipartite pure quantum states with maximal entanglement across balanced bipartitions. They play an important role in quantum secret sharing, quantum error correction, and multipartite quantum information processing~\cite{HCRLL}. If, for every set of parties $T$ satisfying $|T|\le\lfloor N/2\rfloor$, a unit vector $\ket\Psi\in(\C^d)^{\otimes N}$ satisfies
\begin{equation}
 \tr_{T^c}\pr\Psi=\frac{I_{d^{|T|}}}{d^{|T|}},
 \label{eq:ame}
\end{equation}
then the state is called absolutely maximally entangled. Such a state on $N$ parties of local dimension $d$ is denoted by $\AME(N,d)$.

Schlingemann and Werner~\cite{SW} associated quantum error-correcting codes with graphs, and Helwig~\cite{Helwig} established a graph-state criterion for AME states. Goyeneche et al.~\cite{Goyeneche} related AME states to combinatorial designs and multiunitary matrices, while Grassl and R\"{o}tteler~\cite{GR} investigated quantum MDS codes over small fields. Huber, G\"{u}hne, and Siewert~\cite{HGS} proved the nonexistence of seven-qubit AME states. For any fixed number of parties, Keevash's partite decomposition theorem~\cite{Keevash} (Theorem 1.7), together with the orthogonal-array construction~\cite{Goyeneche}, implies AME existence for all sufficiently large local dimensions. K\l{}obus et al.~\cite{Klobus} studied $k$-uniform mixed states, Huber and Grassl~\cite{HG} related quantum MDS codes to highly entangled subspaces, and Ball~\cite{Ball} developed further constructions of quantum MDS codes. Shi et al.~\cite{Shi2021} provided a tensor-product construction of uniform states, and Zhang et al.~\cite{Zhang2024} used orthogonal partitions of orthogonal arrays to construct uniform mixed states. A recent review~\cite{Review} surveys AME states and their connections with multiunitary matrices and combinatorial designs. Shi et al.~\cite{Shi7} completed the existence classification of seven-party AME states using coding methods. Bevins and Bidav~\cite{BB} constructed five AME states from explicit Hermitian self-dual MDS codes. For odd prime powers $q$, Hontarenko and \.{Z}yczkowski~\cite{HZ} established the existence of $\AME(N,q)$ for $2\le N\le2q$. For composite local dimensions, Pandya~\cite{P2} constructed AME states in dimensions twice an odd prime power using uniform mixed states, and subsequently provided a general construction in composite dimensions~\cite{P}, including the sufficient conditions $d\ge211$ for fifteen parties and $d\ge1525$ for seventeen parties. Cheng and Li~\cite{CL} developed self-orthogonal evaluation codes and codes with prescribed Hermitian hull dimensions. McGuire~\cite{McG} constructed quantum MDS codes from stabilizer spaces linear over the prime field. In a complementary nonexistence result, Pandya~\cite{Pnonexist} ruled out $\AME(15,3)$ and sharpened general upper bounds on the number of parties. A unified explicit construction in even characteristic, sharper rank bounds for uniform states, and improved explicit sufficient thresholds for fifteen and seventeen parties therefore remain of interest.

We first construct a class of Hermitian self-dual MDS codes in characteristic two, establishing the range $2\le N\le2q-2$ for stabilizer AME states in even prime-power local dimensions. We then use algebraic curves, graph states, and stabilizer codes to prove $r_N(s)\le s$ for 63 parameter pairs $(N,s)$, where for odd $N$, $r_N(s)$ denotes the minimum rank of an $\lfloor N/2\rfloor$-uniform state of local dimension $s$, including pure states. We apply the coupling theorem of~\cite{P} to obtain corresponding existence families. In particular, we construct $\AME(15,24)$ and other fifteen-party AME states, covering, together with known results, all $d\ge71$ except $210$. We improve Pandya's constructive rank upper bound for seventeen-party eight-uniform states in local dimension 12 from 128 to 60, obtaining $\AME(17,732)$, $\AME(17,780)$, $\AME(17,804)$, and $\AME(17,852)$. In combination with other rank bounds, we reduce the sufficient existence threshold for seventeen parties given in~\cite{P} from 1525 to 1291. Table~\ref{tab:points} lists 26 parameter pairs not directly covered by the preceding general existence theorems of this paper.
 
The remainder of the paper is organized as follows. Section~\ref{sec:prelim} collects the notation and general construction lemmas. Sections~\ref{sec:even} and~\ref{sec:composite} establish the even prime-power existence range and the composite-dimension families, respectively. Sections~\ref{sec:fifteen} and~\ref{sec:other} treat fifteen-party states and other dimensions, including the seventeen-party existence threshold. The appendices provide fixed finite-field data and verification details.

\section{Notation and preliminaries}\label{sec:prelim}
Write $[N]=\{1,\ldots,N\}$ and $T^c=\{i\in[N]:i\notin T\}$. Following~\cite{Klobus,P}, a density operator $\rho$ on $(\C^d)^{\otimes N}$ is called a $k$-uniform state if $\tr_{T^c}\rho=I_{d^k}/d^k$ for every $k$-element subset $T\subseteq[N]$. This definition applies to both pure and mixed states. For odd $N=2k+1$, let $r_N(d)$ denote the minimum rank among all $k$-uniform states, including rank one. In constructions with fixed $N$, $R_s$ denotes a proved upper bound on $r_N(s)$. For the case $s=1$, we set $R_1=1$ and directly project one party of the AME state used in the construction.
For a prime power $s=p^e$, let $K=\F_s$, $L=\F_{s^2}$, $\bar a=a^s$, $\mathrm N(a)=a\bar a$, and $\chi_s(t)=\exp(2\pi\ii\operatorname{Tr}_{K/\F_p}(t)/p)$. The Hermitian inner product is $\langle u,v\rangle_H=\sum_i u_i\bar v_i$. We denote a linear code of length $n$, dimension $h$ and minimum distance $\delta$ by $[n,h,\delta]_{s^2}$. It is maximum distance separable (MDS) if $\delta=n-h+1$. We use $[[n,k,\Delta]]_s$ for a quantum code of length $n$, code-space dimension $s^k$ and quantum minimum distance $\Delta$. For a self-dual stabilizer code with $k=0$, the distance is the minimum weight of the nonzero stabilizer labels. The notation $\delta$ and $\Delta$ distinguishes classical and quantum minimum distances, respectively. For finite-field vectors $(x,z),(x',z')\in\F_s^{2n}$, the trace-symplectic form is $\operatorname{Tr}_{\F_s/\F_p}(x\cdot z'-z\cdot x')$, and symplectic weight is the number of positions for which $(x_i,z_i)\ne(0,0)$~\cite{Ketkar}.
\subsection{Stabilizer codes and AME constructions}
\begin{lemma}\label{lem:stab}
If a linear code $C$ of dimension $h$ over $L$ is Hermitian self-orthogonal and every nonzero codeword has weight greater than $k$, then there exists an $n$-party $k$-uniform state of local dimension $s$ and rank exactly $s^{n-2h}$ (allowing rank one). More generally, a trace-symplectic self-orthogonal additive space of dimension $b$ over $\F_p$ whose nonzero labels all have positional weight greater than $k$ gives the same conclusion with rank $s^n/p^b$.
\end{lemma}
\begin{proof}
By Theorems 13 and 15 of~\cite{Ketkar}, the trace-symplectic self-orthogonal label space gives a stabilizer projector $P$ of rank $s^n/p^b$. See also~\cite{Klobus} for the relationship between stabilizer constructions and uniform states. Write $P$ as the average of the stabilizer group elements. Every nonidentity element has weight greater than $k$, so only the identity term survives in the reduction to any $k$ parties. Hence $P/\tr P$ is $k$-uniform. Hermitian self-orthogonality implies trace-symplectic self-orthogonality. The additive space corresponding to a linear code of dimension $h$ over $L$ has dimension $b=2eh$; substitution yields the result.
\end{proof}

In particular, a Hermitian self-dual MDS code $[2h,h,h+1]_{s^2}$ gives a stabilizer $\AME(2h,s)$ state.

By Lemma 2 of~\cite{Shi2021}, if $\AME(N,a)$ and $\AME(N,b)$ exist, their tensor product, with corresponding parties grouped together, gives $\AME(N,ab)$, since its reduced states are tensor products of the corresponding reduced states. If $h\ge2$ and $\AME(2h,q)$ exists, projecting any party onto a computational basis vector and normalizing gives $\AME(2h-1,q)$. Indeed, the joint reduction to that party and any other $h-1$ parties is $I/q^h$; taking the corresponding diagonal block and multiplying by $q$ gives $I/q^{h-1}$. We use these two properties throughout.
\begin{lemma}[Pandya~\cite{P}, Theorem 1]\label{prop:couple}
Let $N=2k+1$. If $r_N(s)\le R\le q$ and $\AME(N+1,q)$ exists, then $\AME(N,sq)$ exists.
\end{lemma}
Here $q$ need not be a prime power, and $s,q$ need not be coprime. Following the terminology of~\cite{P}, we call $\AME(N+1,q)$ the parent state of a construction that uses it.

\subsection{Graph encodings and partial traces}
\begin{lemma}\label{lem:graph}
Let $s$ be a prime power, $M$ a symmetric matrix of order $n$ over $\F_s$ with zero diagonal, and $L$ a full-row-rank $h\times n$ matrix over $\F_s$. Define
\[
\ket{M;b}=s^{-n/2}\sum_{x\in\F_s^n}\chi_s\left(\sum_{i<j}M_{ij}x_ix_j+b^tx\right)\ket x.
\]
Then $\rho=s^{-h}\sum_{a\in\F_s^h}\pr{M;L^ta}$ has rank $s^h$, and its reduced state on $T$ is maximally mixed if and only if
\begin{equation}
\rk\binom{M_{T^c,T}}{L_T}=|T|.
\label{eq:aug}
\end{equation}
\end{lemma}
\begin{proof}
A nontrivial additive character sums to zero over the field, so distinct labels correspond to orthonormal vectors. Summing over the complementary parties and averaging over the labels gives the matrix element between $y,y'\in\F_s^T$
\[
s^{-|T|}\chi_s(Q_{M_T}(y)-Q_{M_T}(y'))
\mathbf1_{\{M_{T^c,T}(y-y')=0,\ L_T(y-y')=0\}},
\]
where $Q_{M_T}$ is the quadratic polynomial defined by the strictly upper-triangular part of the principal submatrix $M_T$, and $M_{T^c,T}$ denotes the submatrix with row indices in $T^c$ and column indices in $T$. The diagonal entries are all $s^{-|T|}$. All off-diagonal entries vanish if and only if~\eqref{eq:aug} holds.
\end{proof}
In particular, setting $h=0$ (an empty label matrix) gives the rank criterion for pure graph states. The pure-state criterion in prime dimension appears in~\cite{Helwig}; see~\cite{Helwig,SW} for graph states and graph codes, and~\cite{P} for related constructions of uniform mixed states. The criterion above follows directly from the character sum and applies to prime-power dimensions and the specified label matrices.
For $x,z,y\in\F_s^n$, the Weyl operators are defined by $X(x)Z(z)\ket y=\chi_s(z\cdot y)\ket{y+x}$. We use the same notation on a logical space of dimension $s^h$.
\begin{lemma}\label{lem:graph_map}
With the notation of Lemma~\ref{lem:graph}, define the isometry $V\ket a=\ket{M;L^ta}$ ($a\in\F_s^h$), set $U=T^c$, and write $\Phi_T(B)=\tr_U(VBV^\dagger)$. If $\rk\binom{M_{U,T}}{L_T}=|T|$, the maximally mixed input yields a maximally mixed output reduction on $T$. If $\rk M_{U,T}=|T|$, then $\Phi_T(\pr a)=I_{s^{|T|}}/s^{|T|}$ for every logical basis vector $\ket a$. If $[M_{U,T}\mid L_U^{\mathsf T}]$ has full column rank, then $\Phi_T(B)=\tr(B)I/s^{|T|}$ for every logical input. For a Weyl operator supported on $T$, the logical labels of its nonzero compression satisfy~\eqref{eq:logical}.
\end{lemma}
\begin{proof}

Put $A=M_{U,T}$, with $V$ and $\Phi_T$ as in the statement. For $y,y'\in\F_s^T$, write $\delta=y-y'$. Summing directly over $U$ gives
\[
 \bra y\Phi_T(\ket a\bra b)\ket{y'}=
 s^{-|T|}\chi_s(Q_{M_T}(y)-Q_{M_T}(y')+a^tL_T y-b^tL_T y')
 \mathbf1_{\{A\delta+L_U^t(a-b)=0\}},
\]
where $Q_{M_T}$ is the sum of the strictly upper-triangular terms of the restricted quadratic form. If $a=b$ and $A$ has full column rank, only the term with $\delta=0$ survives; hence $\Phi_T(\pr a)=I_{s^{|T|}}/s^{|T|}$. Averaging with $a=b$ imposes the additional constraint $L_T\delta=0$. Thus $\Phi_T(I/s^h)$ is maximally mixed if and only if~\eqref{eq:aug} holds. If $[A\mid L_U^t]$ has full column rank, only $\delta=0,a=b$ survives, giving $\Phi_T(B)=\tr(B)I/s^{|T|}$.

For the Weyl operator $X(x)Z(z)$, compute the row-$t+a$, column-$t$ entry of $V^\dagger X(x)Z(z)V$ directly from the definition. Summing over all coordinates makes this entry zero unless $z-Mx=L^ta$; when this condition holds, the matrix is $X(a)Z(-Lx)$ times a fixed scalar of modulus one. We henceforth use $(a,b)$ as the label of $X(a)Z(-b)$. In particular, if the physical operator is supported on $T$, the logical labels $(a,b)$ of its nonzero compression satisfy
\begin{equation}
 M_{U,T}x_T+L_U^ta=0,\qquad b=L_Tx_T .\label{eq:logical}
\end{equation}
If~\eqref{eq:aug} holds, any nonidentity Weyl operator supported on $T$ whose compression is nonzero corresponds to a nonidentity logical operator, since $a=b=0$ forces $x_T=0,z=0$. The Weyl operators form an orthogonal basis of the operator space, so it suffices to check that every nonidentity operator has zero expectation to establish a maximally mixed reduction. See also~\cite{Ketkar,Helwig} for graph states and finite-field stabilizers.
\end{proof}

\begin{lemma}\label{lem:three}
Let $m\in\{2,3\}$ and let $V_i:\C^{d_i}\to(\C^{d_i})^{\otimes N}$ be isometries for $1\le i\le m$. For each $k$-element subset $T$, write $\Phi_{i,T}(B)=\tr_{T^c}(V_iBV_i^\dagger)$ and $J_i=I_{d_i^k}/d_i^k$. Suppose
\[
 \Phi_{i,T}(I_{d_i}/d_i)=J_i\quad(1\le i\le m),
\]
and, for every such $T$, at least $m-1$ indices $i$ satisfy $\Phi_{i,T}(B)=\tr(B)J_i$ for all linear operators $B$. The choice of indices may depend on $T$. If a density operator $\rho$ on $\bigotimes_i\C^{d_i}$ has all single-party reductions maximally mixed, its image under $V_1\otimes\cdots\otimes V_m$, with the tensor factors grouped by party, is an $N$-party $k$-uniform state of local dimension $\prod_i d_i$ and the same rank as $\rho$.
\end{lemma}
\begin{proof}
Fix $T$ and reorder the encoding factors so that the first $m-1$ indices satisfy $\Phi_{i,T}(B)=\tr(B)J_i$. By linearity, the reduction of the encoded state to $T$ is
\[
 J_1\otimes\cdots\otimes J_{m-1}
 \otimes\Phi_{m,T}(\tr_{1,\ldots,m-1}\rho)
 =J_1\otimes\cdots\otimes J_m.
\]
Hence the state is $k$-uniform. Isometries preserve the nonzero spectrum and thus the rank.
\end{proof}

\subsection{Weyl operator expansions and partial traces}
We use the stabilizer and operator expansion methods of~\cite{Ketkar,Klobus}. Represent a local system of dimension $p^e$ by $e$ systems of dimension $p$, and define
\[
 W(x,z)\ket y=\exp(2\pi\mathrm i z\cdot y/p)\ket{y+x},
 \qquad (x,z)\in\F_p^{2ne}.
\]
The support of a label is counted with respect to the original $n$ parties. The symplectic product is $x\cdot z'-z\cdot x'$. If independent generating rows span a symplectically self-orthogonal space $S$, the corresponding Weyl operators commute pairwise. For $p=2$, multiply each generator by $\mathrm i^{x\cdot z}$ (taking the integer representative $0$ or $1$ of the inner product) so that its square is the identity; in odd characteristic retain the original phase. Choosing the common eigenvalue one, the resulting projector $P_S$ is the product of the averages of powers of the generators. Upon expansion, every label belongs to $S$, and independence of the generating rows ensures that only the zero label contributes to the trace. Consequently, $\rk P_S=p^{ne-\dim S}$.

If $L\subseteq S^\perp$ is a linear subspace and $L\cap S=0$, the Weyl operators labeled by $L$ preserve the image of $P_S$. Multiplying a linear combination of their restrictions by $P_S$ gives a physical Weyl expansion whose labels all belong to $S+L$. If several such subspaces are considered, the label set is contained in the union of the corresponding row spaces. For a set of parties $T$, write $U=T^c$. If a full-row-rank generating matrix $M$ retains full row rank upon restriction to $U$, denoted by $M|_U$, then the row space of $M$ contains no nonzero label supported on $T$.

\begin{lemma}\label{lem:weyl_trace}
Let $P_i$ be the basic projectors of two $n$-party encoding spaces, with local dimensions $d_i=p_i^{e_i}$ ($i=1,2$), and put $J_i=P_i/\tr P_i$. Let $\mathcal A_i$ be a complex linear space of operators supported on the image of $P_i$, containing $J_i$, whose physical Weyl expansion labels lie in a set $\Omega_i$. Suppose that a density operator $\rho\in\mathcal A_1\otimes\mathcal A_2$ has marginals $J_1,J_2$ and that, for every $k$-element set $T$,
\begin{enumerate}
\item $\tr_{T^c}J_i=I_{d_i^k}/d_i^k$ ($i=1,2$);
\item at least one $\Omega_i$ contains no nonzero label supported on $T$,
\end{enumerate}
then $\rho$, with corresponding parties grouped together, is an $n$-party $k$-uniform state of local dimension $d_1d_2$.
\end{lemma}
\begin{proof}
Let $C=\rho-J_1\otimes J_2$. Both marginal partial traces of $C$ are zero. Since $\tr J_i=1$, there is a direct-sum decomposition
\[
 \mathcal A_i=\C J_i\oplus\mathcal A_i^0,\qquad
 \mathcal A_i^0=\{B\in\mathcal A_i:\tr B=0\}.
\]
Under these two direct-sum decompositions, the vanishing marginal partial traces force all components containing $J_i$ to vanish, so $C\in\mathcal A_1^0\otimes\mathcal A_2^0$. For every $B\in\mathcal A_i^0$, the coefficient of the zero label in its Weyl expansion is zero, since all other Weyl operators are traceless. When tracing out $T^c$, only labels supported on $T$ can survive. By condition 2, $\tr_{T^c}B=0$ for at least one factor, and hence $\tr_{T^c} C=0$ (where $T^c$ is traced out separately in both encodings). Condition 1 then gives
\[
 \tr_{T^c}\rho
 =\frac{I_{d_1^k}}{d_1^k}\otimes\frac{I_{d_2^k}}{d_2^k}.
\]
Grouping corresponding positions proves the assertion.
\end{proof}

\subsection{Algebraic geometry codes}
\begin{lemma}\label{lem:curve}
Let $X/\F_s$ be a smooth, projective, geometrically irreducible curve of genus $g\ge2$, with a canonical divisor $K_X$ defined over the base field. Let $L=\F_{s^2}$; a bar denotes the $s$-power Frobenius map, acting on geometric point coordinates by $a\mapsto a^s$ and naturally on divisors and divisor classes. Suppose $h>g-1$ and $E$ is the sum of $2h$ distinct rational points over the base field. If there exists a divisor $D$ defined over $L$ of degree $h+g-1$ satisfying
\begin{equation}
\begin{aligned}
D+\bar D&\sim E+K_X,\\
[D-\bar D]&\notin\{[R-\bar R]:R\ge0,\ \deg R=g-2,\ \bar{\bar R}=R\},
\end{aligned}\label{eq:div}
\end{equation}
then there exists a Hermitian self-dual code $[2h,h,\delta]_{s^2}$ with $\delta\ge h$, and $r_{2h-1}(s)\le s$.
\end{lemma}
\begin{proof}
By $2g-2<\deg D<2h$ and Riemann--Roch, $\ell(D)=h$. At each point $Q$ in $E$, choose a local parameter $u_Q$ defined over the base field and let $a_Q$ be the coefficient of $Q$ in $D$. Even if the supports of $D$ and $E$ intersect, local evaluation can be defined by $f\mapsto(u_Q^{a_Q}f)(Q)$. If a nonzero section vanishes at at least $h+1$ positions, let $T$ be the sum of $h+1$ of those points. Then $R=(f)+D-T$ is an effective divisor of degree $g-2$ defined over $L$. Since $\bar T=T$, we have $[D-\bar D]=[R-\bar R]$, a contradiction. Thus a nonzero section vanishes at at most $h$ positions; evaluation is injective and the code has minimum distance at least $h$.

By the first condition in~\eqref{eq:div}, a differential $\eta$ defined over the base field can be chosen with $(\eta)=D+\bar D-E$. Indeed, requiring the divisor of a differential to be at least the right-hand side imposes linear conditions defined over the base field, and the solution space over the extension has dimension one, hence so does the solution space over the base field. Let $\lambda_Q\in\F_s^\times$ be the coefficient of the term $u_Q^{2a_Q-1}du_Q$ in $\eta$ at $Q$. Surjectivity of the norm gives $v_Q\in L^\times$ satisfying $v_Q\bar v_Q=\lambda_Q$. For $f,f'\in\mathcal L(D)$, the differential $f\bar f'\eta$ has no poles outside $E$ and at most simple poles at the points of $E$; its residue at $Q$ is $\lambda_Q(u_Q^{a_Q}f)(Q)\overline{(u_Q^{a_Q}f')(Q)}$. By the residue theorem, the evaluation code weighted by these column multipliers is Hermitian self-orthogonal. Its dimension is half the length, so it is self-dual. By Lemma~\ref{lem:stab}, there is a $2h$-party $(h-1)$-uniform pure state. Since $h\ge2$, its single-party reduction is $I_s/s$. By the Schmidt decomposition, tracing out one party produces an $(h-1)$-uniform mixed state of rank exactly $s$.
\end{proof}
See~\cite{Stichtenoth} for the theory of algebraic function fields and~\cite{JX,WL} for the residue method for Hermitian self-orthogonal evaluation codes.

\section{AME states in even prime-power local dimensions}\label{sec:even}
In this section, we construct Hermitian self-dual MDS codes by polynomial evaluation over finite fields, with two coordinates for each evaluation point.
\begin{theorem}\label{thm:even}
Let $q=2^m$ with $m\ge1$. For every $1\le h\le q-1$, there exists a Hermitian self-dual MDS code over $\F_{q^2}$ with parameters
\[
 [2h,h,h+1]_{q^2}.
\]
Consequently, a stabilizer $\AME(N,q)$ state exists for every integer $2\le N\le2q-2$.
\end{theorem}
\begin{proof}
Let $K=\F_q$ and $L=\F_{q^2}$. Choose $\theta\in L$ satisfying $\theta+\bar\theta=1$, so $\theta\notin K$ and $c=\theta\bar\theta\in K^\times$. For an arbitrary $S\subset K^\times$ with $|S|=h$, set
\[
 P(X)=\prod_{x\in S}(X-x),\quad t_x=x^{q/2},
 \quad w_x=(t_xP'(x))^{-q/2}.
\]
We have $t_x^2=x$ and $w_x^2t_x=1/P'(x)$. Let $A,B\in L[X]$ satisfy
\[
 \deg A\le\lfloor(h-1)/2\rfloor,\qquad
 \deg B\le\lfloor(h-2)/2\rfloor
\]
(with $B=0$ when $h=1$). Define a length-$2h$ evaluation vector whose two coordinates corresponding to $x$ are
\begin{equation}
 w_x\big(A(x)+\theta t_x B(x),\,
           A(x)+\bar\theta t_xB(x)\big).
 \label{eq:paired}
\end{equation}
The space of polynomial pairs has dimension $h$. For a nonzero pair $(A,B)$, consider
\[
 F(X)=A(X)\bar A(X)+cX B(X)\bar B(X).
\]
Conjugation acts only on the coefficients. If both terms are nonzero, their orders of vanishing at $X=0$ have opposite parity, so they cannot cancel; the same conclusion holds when only one term is nonzero. Thus $F\ne0$ and $\deg F\le h-1$. If either coordinate is zero, then $A(x)$ equals $-\theta t_xB(x)$ or $-\bar\theta t_xB(x)$; taking norms of this equality gives $F(x)=0$ in characteristic two. If both coordinates of a pair vanish, then $\theta+\bar\theta=1$ and $t_x\ne0$ imply $A(x)=B(x)=0$, and hence $(X-x)^2\mid F$. The total number of zero coordinates is therefore at most $h-1$. The evaluation map is injective, and the length, dimension, and minimum distance of the code are $2h,h,h+1$, respectively (the last follows from the Singleton bound).

For another pair $(C,D)$, the combined contribution of the two coordinates to the Hermitian inner product is
\[
 w_x^2t_x(A\bar D+B\bar C)(x).
\]
The two like terms cancel in characteristic two. For $h\ge2$, the polynomial $U=A\bar D+B\bar C$ has degree at most $h-2$. Comparing the coefficient of $X^{h-1}$ in Lagrange interpolation gives
\[
 \sum_{x\in S}\frac{U(x)}{P'(x)}=0.
\]
This proves self-orthogonality. For $h=1$, the two coordinates are equal and the conclusion is immediate. Since the dimension is half the length, the code is self-dual. Lemma~\ref{lem:stab} gives $\AME(2h,q)$.

If $h\ge2$, the projection property above gives $\AME(2h-1,q)$ by projecting any one party. For $q=p^e$, a computational-basis projection is equivalent to $e$ independent measurements of commuting generalized \(Z\)-type Pauli operators. A nonzero outcome remains a stabilizer state, and removing the measured party preserves the stabilizer property. These constructions cover all the even and odd numbers of parties in the theorem.
\end{proof}

Table~\ref{tab:even} gives several instances of Theorem~\ref{thm:even}.
\begin{table}[H]
\centering\small
\caption{Existence ranges in even prime-power local dimensions}\label{tab:even}
\begin{tabular}{rr}\toprule $q$&Range of $N$\\\midrule
4&$2\le N\le6$\\
8&$2\le N\le14$\\
16&$2\le N\le30$\\
32&$2\le N\le62$\\
64&$2\le N\le126$\\
128&$2\le N\le254$\\
256&$2\le N\le510$\\\bottomrule
\end{tabular}
\end{table}
In particular, $\AME(21,16),\allowbreak\AME(22,16),\allowbreak\ldots,\allowbreak\AME(30,16)$ follow from a single formula. The norm-polynomial argument is related to~\cite{HZ}, but our evaluation coordinates are adapted to characteristic two. Section S8 of its supplementary material excludes a particular constant-plus-two-pole kernel in characteristic two, not all characteristic-two constructions. Shorter Hermitian self-dual generalized Reed--Solomon (GRS) codes are known~\cite{Ball}. Zhu and Wan~\cite{WZ} ruled out Hermitian self-dual (extended) GRS codes for $n>q+1$, and Zhao and Ma~\cite{ZM} classified the possibilities for $n\le q+1$. The explicit Hermitian self-dual twisted generalized Reed--Solomon (TGRS) code constructions in~\cite{ZMYS} have lengths $n\mid(q-1)$, $n=q$, $n=2\sqrt q$ for square $q$, or $n=q+1$ for odd $q$, subject to their respective hypotheses. By contrast, Theorem~\ref{thm:even} supplies every even length up to $2q-2$, including lengths exceeding $q+1$. In characteristic two, a quantum MDS code of length $2h$ encoding a one-dimensional code space in Theorem 1.1(d) of~\cite{McG} would require the deletion parameter $u\ge0$ to satisfy $2u+h\le1$, so this family does not cover the case $h\ge2$ here. Part (e) has odd length in characteristic two and hence does not directly give the even-length codes in question. These comparisons concern the cited constructions, not arbitrary TGRS or stabilizer codes. Known instances are not counted again as new parameters.

Our archive of December 22, 2026~\cite{zenodo107} records the characteristic-two construction. Open Quantum Problems entry E14~\cite{OQPissue,OQP} reports that its maintainers read the proof and checked Hermitian self-duality and the MDS property using independent code, exhaustively over the relevant column sets for $q=4,8$ and by sampling for $q=16$. This external check is not journal peer review and does not certify priority for individual parameters. The Grassl code tables~\cite{CT} and the publicly displayed AME table~\cite{tableAME} provide useful references of limited scope, neither of which can exhaust general existence theorems.

\section{AME states in composite local dimensions}\label{sec:composite}
Using the distance criterion in Lemma~\ref{lem:curve} and the graph-state criterion in Lemma~\ref{lem:graph}, we construct low-rank uniform mixed states over finite fields. Lemma~\ref{prop:couple} gives the corresponding existence results in composite dimensions.

\begin{lemma}\label{lem:lowfamilies}
All 63 parameter pairs $(N,s)$ in Table~\ref{tab:families} satisfy $r_N(s)\le s$.
\end{lemma}
\begin{table}[H]
\centering\small
\caption{The 63 parameter pairs satisfying $r_N(s)\le s$ and representative local dimensions. The entries of $N$ and $d$ correspond in order within each row.}\label{tab:families}
\begin{tabular}{rll}
\toprule $s$&$N$&Representative $d$\\\midrule
7&21, 23&77, 91\\
8&21, 23&88, 104\\
9&21, 23, 25, 27&99, 117, 117, 153\\
11&25, 27, 29, 31&143, 187, 187, 187\\
13&29, 31, 33, 35, 37&221, 221, 221, 247, 247\\
16&35, 37, 39, 41, 43&304, 304, 368, 368, 368\\
17&37, 39, 41, 43, 45&323, 391, 391, 391, 391\\
19&41, 43, 45, 47&437, 437, 437, 551\\
23&49, 51, 53, 55&575, 621, 621, 667\\
25&53, 55, 57, 59, 61&675, 725, 725, 775, 775\\
27&57, 59, 61, 63&783, 837, 837, 999\\
29&61, 63, 65&899, 1073, 1073\\
31&65, 67, 69, 71&1147, 1147, 1147, 1147\\
32&67, 69&1184, 1184\\
37&77, 79, 81&1517, 1517, 1517\\
41&85&1763\\
43&89, 91&2021, 2021\\
47&95&2303\\
49&99, 101&2597, 2597\\
53&107&3127\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
We divide the parameters in Table~\ref{tab:families} into the following four cases. For the first three, Lemma~\ref{lem:curve} reduces the problem to constructing evaluation divisors on the relevant curves satisfying~\eqref{eq:div}. Let $2h=N+1$.
 
\textbf{Case 1.} Six plane-quartic parameters. Case 1 of Appendix~\ref{app:rankdetail} gives the curve, divisor class of order four, and distance proof for $(23,8)$; the fixed data for the other five parameters are in Appendix~\ref{app:curve}.
 
\textbf{Case 2.} Forty-four parameters in odd characteristic. For the corresponding genus-four curves, the Jacobians of the three quadratic quotients are used to exclude all difference classes arising from effective divisors of degree two and to construct evaluation divisors satisfying the norm condition; see Case 2 of Appendix~\ref{app:rankdetail} and Appendix~\ref{app:newodd}. Lemma~\ref{lem:curve} yields the required rank bounds.
 
\textbf{Case 3.} Seven parameters in characteristic two. We verify~\eqref{eq:div} using quotient maps of Artin--Schreier curves and fixed divisors; see Case 3 of Appendix~\ref{app:rankdetail} and Appendix~\ref{app:morecurves}. Apply Lemma~\ref{lem:curve} once more.
 
\Needspace{3\baselineskip}\medskip\noindent\textbf{Case 4.} Six parameter pairs from graph states and direct Hermitian self-dual codes.

The pairs $(21,7),(21,8),(21,9),(23,9)$ follow from the graph matrices in Appendix~\ref{app:graph} and Lemma~\ref{lem:graph}. We also have Hermitian self-dual codes $[24,12,12]_{49}$ and $[28,14,14]_{81}$; the fixed generator matrices and exact distance verification appear in Appendix~\ref{app:newcodes}. Lemma~\ref{lem:stab} gives a 24-party 11-uniform pure state and a 28-party 13-uniform pure state. Tracing out one party of each yields mixed states of ranks seven and nine, respectively, so $r_{23}(7)\le7,r_{27}(9)\le9$. The four cases comprise disjoint sets of 6, 44, 7, and 6 pairs, totaling precisely the 63 pairs in Table~\ref{tab:families}.
\end{proof}

\begin{theorem}\label{thm:families}
For any pair $(N,s)$ in Table~\ref{tab:families}, if the integer $q\ge s$ and $\AME(N+1,q)$ exists, then $\AME(N,sq)$ exists. In particular, $\AME(N,sq)$ exists under either of the following conditions:
\begin{enumerate}
\item $q$ is an odd prime power and $q\ge\max\{s,(N+1)/2\}$;
\item $q$ is an even prime power and $q\ge\max\{s,(N+3)/2\}$.
\end{enumerate}
\end{theorem}
\begin{proof}
Lemma~\ref{lem:lowfamilies} gives $r_N(s)\le s$. If $q\ge s$ and the required parent state exists, Lemma~\ref{prop:couple} gives the general assertion. If $q$ is an odd prime power, then $N+1\le2q$, and~\cite{HZ} guarantees the parent state. If $q$ is an even prime power, then $N+1\le2q-2$, and Theorem~\ref{thm:even} guarantees it. Thus the hypotheses of Lemma~\ref{prop:couple} hold in either case.
\end{proof}

Table~\ref{tab:families} gives 63 distinct rank-bound pairs $(N,s)$, in agreement with the fixed public index~\cite{rankarchive}. The corresponding AME existence families follow by combining these rank bounds with Theorem 1 of~\cite{P}; they may overlap and are not 63 independent construction methods. Appendix~\ref{app:coverage} records their provenance and the detailed comparison with other quantum MDS constructions and public tables.

\begin{corollary}\label{cor:16q}
Let $q\ge17$ be an odd prime power. Then $\AME(23,16q)$ and $\AME(25,16q)$ exist.
\end{corollary}
\begin{proof}
For $N=23,25$, Theorem~\ref{thm:even} and~\cite{HZ} give $\AME(N,16)$ and $\AME(N,q)$, respectively. Their tensor product, grouping corresponding parties, proves the assertion.
\end{proof}

\section{Existence of fifteen-party AME states}\label{sec:fifteen}
In this section, we use graph encodings and their reduced maps to construct uniform states. Throughout, the dimension of an encoding system refers to the local dimension at each party, not the dimension of the entire code subspace. In the seven-party case,~\cite{Shi7} uses binary encodings and odd-dimensional graph states to remove off-diagonal terms on different cuts. The idea of correlating logical registers to reduce the rank of a uniform mixed state is described in Section III.5 of~\cite{P}. We use the conditions on reduced maps in Lemmas~\ref{lem:graph_map} and~\ref{lem:three}.

\begin{lemma}\label{lem:15_graphs}
For $s\in\{3,4,5,7,8\}$, there exist isometries $V_s:\C^s\to(\C^s)^{\otimes15}$ and collections $E_s$ of seven-element subsets such that
\[
 \Phi_{s,T}(I_s/s)=I_{s^7}/s^7,
 \qquad
 \Phi_{s,T}(B)=\tr(B)I_{s^7}/s^7\quad(T\notin E_s).
\]
Here $\Phi_{s,T}(B)=\tr_{T^c}(V_sBV_s^\dagger)$. The first identity holds for every seven-element subset $T$, the second for all linear operators $B$ on $\C^s$, and the collections $E_s$ are pairwise disjoint.
\end{lemma}
\begin{proof}
Take the five graph matrices $M$ and single-row labels $L$ in Appendix~\ref{app:15data}. Define $V_s\ket a=\ket{M;L^ta}$ via the graph encoding in Lemma~\ref{lem:graph_map}. Fix a seven-element set $T$ and put $U=T^c$. Write $A=M_{U,T}$, $R=\binom A{L_T}$, and $D=[A\mid L_U^t]$. For each encoding and all $\binom{15}{7}=6435$ seven-element sets $T$, we have $\rk R=7$. Define $E_s=\{T:\rk D<8\}$. Their cardinalities are 535, 274, 154, 18, and 57, respectively, and the sets are pairwise disjoint. If $T\in E_s$, then $\rk D=6$; otherwise the rank is eight. Exact finite-field elimination verifies the ranks and all pairwise intersections of these collections. By the partial-trace formula in Lemma~\ref{lem:graph_map}, the reduction for input $I_s/s$ is always maximally mixed; for $T\notin E_s$, we have $\Phi_{s,T}(B)=\tr(B)I_{s^7}/s^7$.
\end{proof}

\begin{lemma}\label{lem:15_ranks}
Write $r(s)=r_{15}(s)$. For each $s$ in the following table, $r(s)\le R_s$ holds:
\[
\begin{array}{c|rrrrrrrrrrrr}
s&2&3&4&5&6&7&8&10&12&14&15&20\\\hline
R_s&8&3&4&5&8&1&1&4&2&8&3&2
\end{array}
\]
\end{lemma}
\begin{proof}
\Needspace{3\baselineskip}\medskip\noindent\textbf{Case 1.} $s=3,4,5,7,8$.

By Lemma~\ref{lem:15_graphs}, $V_s(I_s/s)V_s^\dagger$ is seven-uniform, giving $r(3)\le3,r(4)\le4,r(5)\le5$. For $s=7,8$, take $M_{ij}=g_{\min(|i-j|,15-|i-j|)}$ with $g_0=0$ and $g_1\cdots g_7$ equal to $(0,0,0,1,2,1,5)$ and $(0,0,1,2,0,2,7)$, respectively. Every corresponding adjacency submatrix has rank seven. Lemma~\ref{lem:graph} with empty labels therefore gives $r(7)=r(8)=1$.

\Needspace{3\baselineskip}\medskip\noindent\textbf{Case 2.} $s=2,14$.
For the local dimension two we use the graph-encoding isometry of Appendix~\ref{app:graph}, writing $t^{\mathsf T}Lx$ in place of $tLx$, where $t\in\F_2^3$ and $L_{hi}=\mathbf1_{h=\lfloor i/5\rfloor}$. Set $B_{ij}=c_{\lfloor i/5\rfloor}[5\lfloor j/5\rfloor+((j-i)\bmod5)]$, indexing from zero. The three row vectors $c_0,c_1,c_2$ are
\[
 \begin{aligned}c_0&=(0,0,1,1,0,0,0,0,1,0,0,1,0,0,0),\\c_1&=(0,0,1,0,0,0,0,1,1,0,0,0,0,1,0),\\c_2&=(0,0,0,0,1,0,0,1,0,0,0,0,1,1,0).\end{aligned}
\]
Appending $L_T$ below the adjacency submatrix always gives a matrix of rank seven. Thus the logical input $I_8/8$ gives $r(2)\le8$. Taking its product with the seven-dimensional pure state above yields $r(14)\le8$.
For the constructions in local dimensions six and ten, we need to determine the nonzero logical compressions of physical Weyl operators supported on $T$ in the binary encoding. By Eq.~\eqref{eq:logical} of Lemma~\ref{lem:graph_map}, their logical labels satisfy
\begin{equation}
 B[U,T]x_T+L_U^{\mathsf T}a=0,\qquad b=L_Tx_T,\qquad
 \ell=\sum_{h=0}^2 2^h(b_h+8a_h).\label{eq:15logical}
\end{equation}
Since the stacked matrix has full column rank, a nonidentity physical Weyl operator cannot compress to a nonzero identity logical operator. Lemma~\ref{lem:graph_map} also applies to the graph encodings in local dimensions three and five. Below we verify that the joint logical state has zero expectation for each nonidentity Weyl operator that can survive.
\Needspace{3\baselineskip}\medskip\noindent\textbf{Case 3.} $s=6$.
For every $T\in E_3$, the label space in~\eqref{eq:15logical} contains none of the labels $30,43,53$. For the first two labels take $P=X\otimes Y\otimes Z$ and $Q=Y\otimes Z\otimes X$, with $Y=\ii XZ$. They anticommute and both square to identity. Choosing an orthonormal basis of the eigenspace of $Q$ with eigenvalue one, together with its image under $P$, puts the two operators in the form of $X,Z$ on the first qubit tensored with $I_4$. On the first qubit and the three-dimensional logical party take the equally weighted mixture of the following two vectors and tensor it with $I_4/4$:
\[
 (\sqrt2\ket{0,0}+\ket{1,1})/\sqrt3,\qquad
 (\ket{0,1}+\sqrt2\ket{1,2})/\sqrt3 .
\]
The two vectors are orthogonal, their averaged reductions are $I_2/2,I_3/3$, and the total rank is eight. The nonidentity binary components involve only $P,Q,\ii PQ$. If $T\notin E_3$, every nonidentity physical Weyl operator in the ternary encoding has zero compression; if $T\in E_3$, the three binary labels above are absent from the allowed logical label space. Thus all joint expectations vanish when both encoding-system logical operators are nonidentity. When only one logical operator is nonidentity, its expectation vanishes because the reduced state is maximally mixed. Therefore $r(6)\le8$.
\Needspace{3\baselineskip}\medskip\noindent\textbf{Case 4.} $s=10$.
Here we use the five-dimensional graph for the local-dimension-ten construction in Appendix~\ref{app:15data}, distinct from the five-dimensional graph of Lemma~\ref{lem:15_graphs}. For $r,j\in\{0,1\}$ and $0\le i\le3$, write uniquely $i=e_0+2e_1$ with $e_0,e_1\in\{0,1\}$, and set $w_{0i}=4-i,w_{1i}=i+1$. Take the equally weighted mixture of four orthogonal vectors
\[
 \ket{\xi_{rj}}=\sum_{i=0}^3\sqrt{w_{ri}/10}\,(-1)^{j(e_0+e_1)}\ket{e_0,e_1,j}\ket{i+r}.
\]
The four vectors have disjoint supports and are individually normalized, so the rank is four. We verify the reductions and operator support as follows.

For fixed $i,j$, the weight is $(4-i+i+1)/40=1/8$; for each fixed five-valued symbol the total weight is $8/40=1/5$. Neither reduction has off-diagonal entries. With the phases removed, the third qubit is independent and maximally mixed. Restoring the phases conjugates the operators according to $X_0\mapsto X_0 Z_2, X_1\mapsto X_1 Z_2$, leaving the two $Z$ operators unchanged. The binary labels in the Pauli expansion are therefore contained in
\[
 W=\langle 1,2,12,20\rangle_{\F_2},\quad\text{that is,}\quad a_2=0,\quad b_2=a_0+a_1 .
\]
Let $u$ be the dimension of the intersection of the label space in~\eqref{eq:15logical} with $W$, and let $v=8-\rk D_5$, where $D_5=[M_{U,T}\mid L_U^t]$ is defined by the five-dimensional graph and label for the ten-dimensional construction. This graph also passes the criterion for the averaged input. The list of all $(u,v)$ and their multiplicities is
\[
 (0,0):4690,\quad (0,2):150,\quad (2,0):1590,\quad (4,0):5 .
\]
Thus $uv=0$. If $v=0$, every nonidentity physical Weyl operator in the five-dimensional encoding has zero compression. If $v>0$, then $u=0$, so no label of a nonidentity logical operator arising from a physical operator supported on $T$ in the binary encoding belongs to $W$. Such operators are therefore Hilbert--Schmidt orthogonal to the Pauli expansion of the logical density operator. The same expectation calculation as for dimension six gives $r(10)\le4$.
\Needspace{3\baselineskip}\medskip\noindent\textbf{Case 5.} $s=12,15,20$.
By Lemma~\ref{lem:15_graphs}, the collections $E_s$ for the two chosen encodings are disjoint, so the conditions of Lemma~\ref{lem:three} hold. It remains to construct a low-rank state on the logical subsystems with all single-party reductions maximally mixed. For $m=3,4$, take a $2\times m\times(m+1)$ pure state, using $F_{ij}=i+j$, row weights $2(m-j),2(j+1)$ and denominator $2m(m+1)$. No symbol repeats within a row or column, and the sums of the weights over each row, column and symbol are $m(m+1),2(m+1),2m$, respectively. Thus the tripartite pure state with amplitudes given by the square roots of the normalized weights has maximally mixed single-party reductions. Tracing out the first party gives a rank-two mixed state; encode the remaining parties using $V_m,V_{m+1}$. Lemma~\ref{lem:three} gives $r(12),r(20)\le2$.
 
For $3\times3\times5$, take $F,W$ as the symbol and weight matrices, respectively,
\[
F=\begin{pmatrix}4&2&3\\1&4&2\\2&3&0\end{pmatrix},\qquad
W=\begin{pmatrix}3&6&6\\9&6&0\\3&3&9\end{pmatrix}.
\]
The normalization denominator is 45. Each row and column of the symbol matrix has no repeated symbol, the row and column weight sums are 15, and each symbol weight sum is nine. Thus all single-party reductions of the tripartite pure state are maximally mixed. Tracing out the first party gives a rank-three mixed state; after encoding by $V_3\otimes V_5$, we obtain $r(15)\le3$.
\end{proof}

\begin{theorem}\label{thm:15}
For every integer $d$ satisfying $d\in\{24,60\}$ or $71\le d\le209$, there exists $\AME(15,d)$.
\end{theorem}
\begin{proof}
\Needspace{5\baselineskip}\medskip\noindent\textbf{Case 1.} $d=24$.

Take the ternary graph encoding $V_3$ in Appendix~\ref{app:15data} and the eight-dimensional graph encoding $\widetilde V_8$ defined by the matrices $\widetilde M_8,\widetilde L_8$. Choose three distinct elements $0,1,t$ in $\F_8=\F_2[t]/(t^3+t+1)$ and set
\[
 \ket\lambda=\frac{\ket{0,0}+\ket{1,1}+\ket{2,t}}{\sqrt3},
 \qquad
 \ket\Psi=(V_3\otimes\widetilde V_8)\ket\lambda.
\]
Grouping corresponding parties gives a fifteen-party unit vector of local dimension 24. For each seven-element set $T$ and $U=T^c$, use the notation of Lemma~\ref{lem:15_graphs}: let $A_s=M_{s,U,T}$, $B_s=\binom{A_s}{L_{s,T}}$, and $D_s=[A_s\mid L_{s,U}^t]$, using the matrices with tildes when $s=8$. Checking all 6435 seven-element sets gives $\rk B_3=\rk A_8=7$, with the remaining ranks distributed as follows:
\[
\begin{array}{c|rrr}
(\rk D_3,\rk D_8)&(8,8)&(8,7)&(6,8)\\\hline
\text{Count}&5190&710&535
\end{array}
\]
Let $t_0=0,t_1=1,t_2=t$ (using integer representatives of the ternary field as indices) and write $\widetilde\Phi_{8,T}$ for the reduced map of the eight-dimensional encoding. By Lemma~\ref{lem:graph_map}, the reduction of $\ket\Psi$ on $T$ is
\[
 \frac13\sum_{a,b\in\F_3}
 \Phi_{3,T}(\ket a\bra b)\otimes
 \widetilde\Phi_{8,T}(\ket{t_a}\bra{t_b}).
\]
If $a\ne b$, then $t_a\ne t_b$, and the rank distribution ensures that at least one of $D_3,D_8$ has full column rank, so the corresponding off-diagonal term vanishes. If $a=b$, then $\rk A_8=7$ guarantees that the second-factor reduction is $I_{8^7}/8^7$; moreover, $\rk B_3=7$ implies that the equally weighted average of the three diagonal terms of the first factor is $I_{3^7}/3^7$. Therefore
\[
 \tr_U\pr\Psi=\frac{I_{3^7}}{3^7}\otimes\frac{I_{8^7}}{8^7}
 =\frac{I_{24^7}}{24^7},
\]
This gives $\AME(15,24)$.

\Needspace{3\baselineskip}\medskip\noindent\textbf{Case 2.} $d\in\{60,84,105,120,140,168\}$.

Choose three distinct local dimensions $a,b,c$ from Lemma~\ref{lem:15_graphs} and their corresponding encodings. Given an $a\times b$ symbol matrix $F$ and a nonnegative integer weight matrix $W$, put $d=abc$. Take
\[
 \ket\lambda=\sum_{i=0}^{a-1}\sum_{j=0}^{b-1}\sqrt{W_{ij}/d}\,\ket{i,j,F_{ij}},
 \qquad \ket\Psi=(V_a\otimes V_b\otimes V_c)\ket\lambda .
\]
Group each triple of basis vectors $\ket{x,y,z}$ at the same party as $\ket{bcx+cy+z}$. Symbols are indexed from zero. The six fixed symbol and weight matrices are as follows:
{\small\setlength{\arraycolsep}{3pt}\[
d=60,\qquad F=\begin{bmatrix}2&3&4&0\\1&4&0&2\\4&2&1&3\end{bmatrix},\qquad W=\begin{bmatrix}2&3&9&6\\12&2&6&0\\1&10&0&9\end{bmatrix}.\]}
{\small\setlength{\arraycolsep}{3pt}\[
d=84,\qquad F=\begin{bmatrix}4&6&1&2\\2&4&3&5\\5&1&4&0\end{bmatrix},\qquad W=\begin{bmatrix}6&12&6&4\\8&3&12&5\\7&6&3&12\end{bmatrix}.\]}
{\small\setlength{\arraycolsep}{3pt}\[
d=105,\qquad F=\begin{bmatrix}6&5&1&3&2\\0&6&4&5&3\\3&1&5&0&6\end{bmatrix},\qquad W=\begin{bmatrix}6&3&0&11&15\\11&3&15&6&0\\4&15&6&4&6\end{bmatrix}.\]}
{\small\setlength{\arraycolsep}{3pt}\[
d=120,\qquad F=\begin{bmatrix}3&4&1&5&7\\5&2&3&6&0\\1&3&6&0&2\end{bmatrix},\qquad W=\begin{bmatrix}2&15&8&0&15\\15&6&10&9&0\\7&3&6&15&9\end{bmatrix}.\]}
{\small\setlength{\arraycolsep}{3pt}\[
d=140,\qquad F=\begin{bmatrix}1&3&4&6&2\\2&1&6&4&3\\3&4&5&2&0\\6&0&1&3&4\end{bmatrix},\qquad W=\begin{bmatrix}8&11&0&16&0\\20&8&4&3&0\\0&2&20&0&13\\0&7&4&9&15\end{bmatrix}.\]}
{\small\setlength{\arraycolsep}{3pt}\[
d=168,\qquad F=\begin{bmatrix}5&0&3&1&6&2&7\\2&7&4&0&5&1&6\\0&5&1&7&2&3&4\end{bmatrix},\qquad W=\begin{bmatrix}6&21&11&3&12&3&0\\18&0&6&0&12&11&9\\0&3&7&21&0&10&15\end{bmatrix}.\]}
No symbol of $F$ repeats within a row or column. Therefore any two coordinates of a support triple determine the third. Tracing out any two factors eliminates all off-diagonal entries of the remaining single-party reduction. The row, column, and symbol weight sums are $bc,ac,ab$, respectively. These three conditions can be checked directly in each table. It follows that $\ket\lambda$ is normalized and the three single-party reductions are $I_a/a,I_b/b,I_c/c$, respectively.

By Lemma~\ref{lem:15_graphs}, for any seven-element subset $T$, at most one encoding fails $\Phi_{s,T}(B)=\tr(B)I_{s^7}/s^7$. Hence the tensor product of the three encodings meets the conditions of Lemma~\ref{lem:three}. Applying it to the logical pure state with maximally mixed single-party reductions yields a seven-uniform pure state. For each of the six dimensions we choose the three encodings according to the numbers of rows, columns and symbols of the corresponding matrix, obtaining direct constructions for $d=60,84,105,120,140,168$.

\Needspace{3\baselineskip}\medskip\noindent\textbf{Case 3.} The remaining dimensions in $71\le d\le209$.

Lemma~\ref{lem:15_ranks} yields the rank bounds in Table~\ref{tab:15}. Let $d=\prod_{i=1}^{\ell}p_i^{e_i}$ be the prime factorization, with distinct $p_i$. Multiply the prime-power factors belonging to $\{2,3,4,5,7,8\}$ to obtain $s$, and the remaining factors to obtain $q$ (the empty product is one).

In this interval, $q=1$ occurs precisely for $d=84,105,120,140,168$, already handled in Case 2. We therefore need only consider $q>1$, whose prime-power factors are all among $9,11,13$ or at least 16. The sixteen-party parent states for odd prime-power factors follow from~\cite{HZ} and those for even prime-power factors from Theorem~\ref{thm:even}. Their tensor product, with corresponding parties grouped, gives $\AME(16,q)$. Factoring each integer in $71\le d\le209$ and grouping the factors as above gives all the nonempty cases in the table. The minimum $q$ in the third column is always at least $R_s$ (the five direct-construction parameters and the remaining 134 parameters using parent states are verified by the accompanying programs). For $s>1$, Lemma~\ref{prop:couple} gives the result; when $s=1$, project one party of the parent state.
\end{proof}

The rank bounds $r_{15}(2)\le8$, $r_{15}(4)\le4$, $r_{15}(5)\le5$, $r_{15}(20)\le2$, and the pure state $\AME(15,140)$ already appear in Appendix H of~\cite{P}. The pure states $\AME(15,7),\AME(15,8)$ are known; see~\cite{P,CT,OQP}. We retain the unified construction above without counting these known bounds again as new existence results.
\begin{table}[H]\centering\small
\caption{All nonempty cases of the fifteen-party interval decomposition. The third column gives the minimum $q$ in the relevant case.}\label{tab:15}
\begin{tabular}{rrr@{\qquad}rrr}\toprule
$s$&$R_s$&Minimum $q$&$s$&$R_s$&Minimum $q$\\\midrule
1&1&71&8&1&9\\
2&8&37&10&4&9\\
3&3&25&12&2&11\\
4&4&19&14&8&9\\
5&5&16&15&3&11\\
6&8&13&20&2&9\\
7&1&11&&&\\\bottomrule
\end{tabular}
\end{table}
\begin{corollary}\label{cor:15} For every $d\ge71$ with $d\ne210$, there exists $\AME(15,d)$.\end{corollary}
\begin{proof}
This follows from Theorem~\ref{thm:15} and the result for $d\ge211$ in~\cite{P}.
\end{proof}
We make no assertion about $d=210$. Reproducing the inputs and recurrence in Appendix H of~\cite{P}, Theorem~\ref{thm:15} covers eleven dimensions for which that recurrence does not reach rank one: $24,60,78,84,90,102,$\allowbreak $105,114,120,138,168$. Even after adding all fifteen-party $2q$ families from Theorem II.3 of~\cite{P2}, these eleven entries do not reach rank one. For dimension 120, an alternative derivation using a sixteen-party ten-dimensional parent state cannot yet be verified from the table entry. The pair $(15,24)$ was already given in the authors' fixed public record of December 27~\cite{dec27ame} and is not counted separately as a new discovery. This comparison is limited to the specified constructions.

\section{Existence of AME states for other parameters}\label{sec:other}
We first obtain rank bounds for seventeen-, nineteen-, and twenty-one-party uniform states, then apply Lemma~\ref{prop:couple} to obtain concrete parameters and a sufficient existence range for seventeen parties.

\begin{lemma}\label{lem:17_ranks}
For the following values of $s$, we have $r_{17}(s)\le R_s$:
\[
\begin{array}{c|rrrrrrr}
s&2&3&4&6&8&12&24\\\hline
R_s&64&27&16&216&1&60&6
\end{array}
\]
In addition, $r_{19}(2)\le64$, $r_{19}(3)\le81$, and $r_{21}(4)\le64$.
\end{lemma}
\begin{proof}
The rank bounds $r_{17}(2)\le64$, $r_{17}(3)\le27$, and $r_{17}(6)\le216$ appear in Appendix H of~\cite{P}, and $r_{17}(8)=1$ is also known~\cite{P,Pgit,CT}. Independent verification for local dimensions two, six and eight is given in Appendices~\ref{app:tailrank} and~\ref{app:mother17}. We first construct seventeen-party mixed states in local dimensions three, four, twelve, and twenty-four, and then establish the nineteen- and twenty-one-party rank bounds. The rank bound in local dimension three is not new.
The constructions below use the Weyl label expansion and partial-trace criterion of Lemma~\ref{lem:weyl_trace}. If the basic stabilizer generating matrix retains full row rank on $T^c$, the normalized basic projector has a maximally mixed reduction on $T$. If the extended label set is contained in the union of the row spaces of several generating matrices, checking full row rank of each matrix on $T^c$ suffices to exclude all nonzero labels.

\Needspace{3\baselineskip}\medskip\noindent\textbf{Case 1.} $s=24$.
The basic matrix $G_3$ is the fourteen-row matrix $G_3$ in Appendix~\ref{app:17data}, with the first seventeen columns giving $x$ and the last seventeen giving $z$. Append the four rows of $H_3$ from Appendix~\ref{app:17data} to form $M_3$. Direct elimination gives $\rk M_3=18$; every row of $G_3$ is symplectically orthogonal to every row of $M_3$, and the symplectic Gram matrix of $H_3$ is
\[
 \begin{pmatrix}0&0&1&1\\0&0&1&0\\2&2&0&0\\2&0&0&0\end{pmatrix}.
\]
This matrix is invertible. Hence on the image of the basic projector of rank $3^{17-14}=27$, the four rows generate two standard pairs of ternary Weyl operators. Specifically, ordered as $h_1,h_2,h_4,h_3-h_4$, the first two rows and the last two have symplectic pairing matrix equal to the identity. The joint eigenspaces of the first two rows are shifted into one another by the last two; all nine spaces have dimension three. Choosing an orthonormal basis in one eigenspace and translating it to the others identifies the image with $\mathbb C^9\otimes\mathbb C^3$, and the algebra generated by the appended rows is $M_9(\mathbb C)\otimes I_3$.
We next construct the logical space of the eight-dimensional encoding system.
Let $K=\F_2[t]/(t^6+t+1)$, encoding elements by their polynomial coefficients in increasing order of degree. Take $\bar x=x^8$ with fixed field $F=\F_8$. Set
\[
 a=(3,47,28,49,13,32,15,57,32),\quad A_{ij}=a_{(j-i)\bmod9}.
\]
The matrix $[I_9\mid A]$ is Hermitian self-orthogonal. Deleting its first row and first column gives the $8\times17$ matrix $C$. Put $\theta=t^5+t$; then $\theta+\bar\theta=1$. Decompose each symbol $x+\theta z$ with $x,z\in F$, expressing $x$ in a binary basis of $F$ and $z$ in the trace-dual basis. Hermitian self-orthogonality implies binary symplectic self-orthogonality, since
\[
 (x+\theta z)\overline{(x'+\theta z')}+\overline{(x+\theta z)}(x'+\theta z')=xz'+zx'.
\]
Multiplying each of the eight rows by $1,t,\ldots,t^5$ gives 48 independent binary rows. The basic projector has rank $2^{51-48}=8$. Allowing all logical operators, the extended label space is the symplectic orthogonal complement of the basic space. Indeed, operators supported on the projector's image commute with the stabilizer, and their Weyl expansions have labels only in this orthogonal complement.

We now construct the rank-six mixed state.
The binary dimension of the label space in the symplectic orthogonal complement of the eight-dimensional encoding supported on $T$ is exactly $48-6\rk_K(C|_T)$. The symplectic space on $T$ has dimension $6\cdot8$, and the rank of the orthogonality constraints equals the binary rank of the basic rows restricted to $T$. Set
\[
 d_3=18-\rk_{\F_3}(M_3|_U),\qquad d_8=8-\rk_K(C|_T).
\]
For all $\binom{17}{8}=24310$ choices of $T$, the ranks of $G_3|_U$ and $C|_U$ are 14 and eight, respectively. Classifying by $(d_3,d_8)$ gives
\begin{center}\begin{tabular}{crrrr}\toprule
$(d_3,d_8)$&$(0,0)$&$(2,0)$&$(0,1)$&Both nonzero\\\midrule
Number of subsets&21646&2628&36&0\\\bottomrule
\end{tabular}\end{center}
The two encodings use the original order of positions. Every entry in the table is checked by finite-field elimination.
On $\mathbb C^9\otimes\mathbb C^8\otimes\mathbb C^2$, take
\[
 \ket\phi=\frac1{\sqrt{72}}\sum_{i=0}^7\left(
 \sqrt{8-i}\ket{i,i,0}+\sqrt{i+1}\ket{i+1,i,1}\right).
\]
Any two coordinates determine a support term, so the single-party reductions are diagonal. The unnormalized weight sums for each coordinate of the first, second and third parties are eight, nine and 36, respectively. Thus all three are maximally mixed. Let $\sigma=\tr_{\mathbb C^2}\ket\phi\langle\phi\rvert$. Then $\sigma$ has rank two, with both nonzero eigenvalues equal to $1/2$.

Place the first party of $\sigma$ in the nine-dimensional logical subsystem of the ternary encoding, and the second party in the image of the projector of the eight-dimensional encoding. On the remaining three-dimensional multiplicity space of the ternary encoding, take the independent state $I_3/3$. The reductions of the resulting $\rho_{24}$ to the two encoding systems are their normalized basic projectors, respectively. Its rank is $2\cdot3=6$, and all six nonzero eigenvalues are $1/6$.

By the rank checks above, if $d_3=0$, the extended label space of the ternary encoding contains no nonzero label supported on $T$; if $d_8=0$, the same holds for the eight-dimensional encoding. The table shows that at least one of these conditions holds, and the normalized reductions of both basic projectors are maximally mixed. Thus, by Lemma~\ref{lem:weyl_trace}, after grouping corresponding parties we have
\[
 \tr_U\rho_{24}=I_{24^8}/24^8\qquad (|T|=8).
\]

Hence $r_{17}(24)\le6$.

\Needspace{4\baselineskip}\medskip\noindent\textbf{Case 2.} $s=3,4,12$.

Take the basic matrices $G_3,G_4$ and additional matrices $Q_3,K_4$ in Appendix~\ref{app:17data}, where $G_3,Q_3$ are taken from the fixed data of~\cite{P,Pgit}. Let $P_3,P_4$ be the basic stabilizer projectors of ranks 27 and 16, respectively. The matrix $\binom{G_3}{Q_3}$ is symplectically self-orthogonal and has rank 16. The two Weyl operators associated with $Q_3$ give a joint spectral decomposition on the image of $P_3$. Denote the nine orthogonal projectors, ordered lexicographically by eigenvalue pairs $(\omega^a,\omega^b)$ ($a,b=0,1,2$, $\omega=\exp(2\pi\mathrm i/3)$), by $F_1,\ldots,F_9$. Each has rank three and $\sum_j F_j=P_3$. Indeed, each joint spectral projector is obtained by averaging powers of the operators corresponding to 16 independent ternary stabilizer labels, of which only the zero label contributes to the trace. Thus $\tr F_j=3^{17-16}=3$.

The first four rows of $K_4$ define Hermitian Weyl operators $Z_1,Z_2,Z_3,Z_4$, respectively, and the fifth defines $X_4$. These five rows are symplectically orthogonal to every row of $G_4$, and are independent together with the 30 rows of $G_4$. Of the five additional operators, only $Z_4,X_4$ anticommute; all other pairs commute. The joint spectral projectors of the first four operators on the image of $P_4$ have rank one, since the 30 basic generating rows and four additional rows are independent, giving trace $2^{34-34}=1$ for each projector. Choose an orthonormal basis $\ket{a_1a_2a_3a_4}$ ($a_i\in\F_2$) in these 16 one-dimensional spaces so that the eigenvalue of $Z_i$ is $(-1)^{a_i}$. Since $X_4^2=I$, the phases can be chosen so that $X_4$ flips only the last bit.

Take $a_1,a_2$ as integers $0$ or $1$ and put $b=2a_1+a_2$. For $b=0,1,2,3$, on the four-dimensional subspace with first two bits fixed at $(a_1,a_2)$, define the following operators in the order $00,01,10,11$ of the remaining two bits:
\[
 J_{2b+1}=\frac1{18}\begin{bmatrix}
 3&3\sqrt5&0&0\\3\sqrt5&15&0&0\\0&0&9&3\sqrt5\\0&0&3\sqrt5&5
 \end{bmatrix},\qquad
 J_{2b+2}=\frac1{18}\begin{bmatrix}
 15&-3\sqrt5&0&0\\-3\sqrt5&3&0&0\\0&0&9&-3\sqrt5\\0&0&-3\sqrt5&5
 \end{bmatrix}.
\]
Extend them by zero on the other subspaces and take
\[
 J_9=\frac49\sum_{a_1,a_2\in\F_2}\pr{a_1a_2 11}.
\]
The two $2\times2$ diagonal blocks of each of the first eight $J_j$ have zero determinant and positive trace, so $J_1,\ldots,J_8$ are positive semidefinite operators of rank two. The operator $J_9$ is positive semidefinite of rank four. Direct summation gives
\[
 \tr J_j=\frac{16}{9}\ (1\le j\le9),\qquad
 \sum_{j=1}^{9}J_j=P_4.
\]
The diagonal part of each $J_j$ is a linear combination of products of $Z_1,\ldots,Z_4$. Let
\[
 E_{a_1a_2}=\frac14(I+(-1)^{a_1}Z_1)(I+(-1)^{a_2}Z_2)
\]
be the orthogonal projector fixing the first two bits (the identity acts on the image of $P_4$). The off-diagonal parts of $J_{2b+1}$ and $J_{2b+2}$ are respectively $\pm(\sqrt5/6)E_{a_1a_2}X_4$, and $J_9$ has no off-diagonal part. Thus their logical Weyl labels are contained in the union of the label space generated by $Z_1,\ldots,Z_4$ and the label space generated by $Z_1,Z_2,X_4$. Define
\[
 \rho_{12}=\frac1{48}\sum_{j=1}^{9} F_j\otimes J_j.
\]
Every summand is positive semidefinite, and
\[
 \tr\rho_{12}=\frac{9\cdot3\cdot(16/9)}{48}=1,
 \quad
 \tr_4\rho_{12}=\frac{P_3}{27},
 \quad
 \tr_3\rho_{12}=\frac{P_4}{16},
\]
where $\tr_4,\tr_3$ denote tracing out the entire four-dimensional and ternary encoding systems, respectively. The images of the $F_j$ are pairwise orthogonal, so
\[
 \rk\rho_{12}=\sum_{j=1}^9\rk F_j\,\rk J_j=3(8\cdot2+4)=60.
\]

Match position $j$ of the ternary encoding with position $\pi_j$ of the four-dimensional encoding, using zero-based indices, where
\[
 \pi=(0,13,10,8,16,2,7,5,14,3,11,12,15,9,1,4,6).
\]
Write $M_3'=\binom{G_3}{Q_3}$, let $M_Z$ be the 34-row matrix formed by $G_4$ and the first four rows of $K_4$, and let $M_X$ be the 33-row matrix formed by $G_4$ and rows 1, 2, and 5 of $K_4$. For an arbitrary eight-element set $T$, put $U=T^c$. The basic matrices $G_3,G_4$ retain full row rank on $U,\pi(U)$, respectively. Over all 24310 subsets, the rank deficiencies of the three extended matrices,
\[
 (16-\rk M_3'|_U,\ 34-\rk M_Z|_{\pi(U)},\ 33-\rk M_X|_{\pi(U)})
\]
have the following exact distribution:
\[
\begin{array}{c|rrrrrr}
\text{Rank deficiency}&(0,0,0)&(0,0,1)&(0,2,0)&(0,2,1)&(0,2,2)&(2,0,0)\\\hline
\text{Count}&21206&1254&625&1034&16&175
\end{array}
\]
Hence whenever the ternary extended matrix fails to have full row rank on the complement, both four-dimensional extended matrices have full row rank. The physical Weyl labels of $F_j$ all belong to the row space of $M_3'$, while those of $J_j$ all belong to the union of the row spaces of $M_Z$ and $M_X$ (including the basic stabilizer labels). Thus, for every eight-element set $T$, at least one factor has a label set containing no nonzero label supported on $T$, and the normalized reductions of both basic projectors are maximally mixed. By Lemma~\ref{lem:weyl_trace}, grouping corresponding parties makes $\rho_{12}$ an eight-uniform state of seventeen parties with local dimension 12. Hence $r_{17}(12)\le60$, improving the bound of 128 obtained by the fixed construction in Appendix H of~\cite{P}; we do not claim that 60 is the minimum rank. The ranks of the basic projectors also give $r_{17}(3)\le27$ and $r_{17}(4)\le16$. All inputs and rank checks are in Appendix~\ref{app:17data} and the accompanying verification programs.

\Needspace{3\baselineskip}\medskip\noindent\textbf{Case 3.} Nineteen and twenty-one parties.

Lemmas~\ref{lem:graph_more} and~\ref{lem:codes_more} provide the three sets of fixed matrices and check their symplectic orthogonality, distance or cross ranks. Lemmas~\ref{lem:stab} and~\ref{lem:graph} yield the rank bounds as appropriate.
\end{proof}

\begin{theorem}\label{thm:points}
For every pair $(N,d)$ listed in Table~\ref{tab:points}, an $\AME(N,d)$ state exists.
\end{theorem}
\begin{table}[H]
\centering\small
\caption{The 26 parameter pairs not directly covered by the preceding general theorems.}\label{tab:points}
\begin{tabular}{@{}cp{0.79\columnwidth}@{}}\toprule
$N$&$d$\\\midrule
15&66\\
17&68, 76, 92, 108, 116, 124, 148, 164, 168, 172, 188, 196, 212, 236, 244, 252, 732, 780, 804, 852\\
19&134, 249\\
21&268, 284, 292\\\bottomrule
\end{tabular}
\end{table}
\begin{proof}
By Lemma~\ref{lem:15_ranks}, $r_{15}(6)\le8$, which together with $\AME(16,11)$ gives $\AME(15,66)$ by the coupling construction. By Lemma~\ref{lem:17_ranks}, $r_{17}(4)\le16$. Take
\[
\begin{gathered}
q\in\{17,19,23,27,29,31,37,41,43,47,49,\\53,59,61,63\};
\end{gathered}
\]
Except for 63, all listed $q$ are odd prime powers at least nine, so $\AME(18,q)$ follows from~\cite{HZ}. Grouping corresponding parties in the tensor product of the eighteen-party parent states of local dimensions seven and nine from Appendix~\ref{app:mother17} and~\cite{HZ} gives the parent state of dimension 63. Hence Lemma~\ref{prop:couple} yields $\AME(17,4q)$. Combining $r_{17}(24)\le6$ from Lemma~\ref{lem:17_ranks} with $\AME(18,7)$ gives $\AME(17,168)$.

Using $r_{17}(12)\le60$ from the same lemma, take $q\in\{61,65,67,71\}$. The integers 61, 67, and 71 are primes greater than nine, and the corresponding eighteen-party parent states follow from~\cite{HZ}. For $65=5\cdot13$, the tensor product of the five-dimensional parent state in Appendix~\ref{app:mother17} and the thirteen-dimensional parent state from~\cite{HZ}, with corresponding parties grouped, gives $\AME(18,65)$. Since all four $q$ are at least 60, Lemma~\ref{prop:couple} yields $\AME(17,732)$, $\AME(17,780)$, $\AME(17,804)$, and $\AME(17,852)$.
Using Lemma~\ref{lem:17_ranks}, choose $s=2,3$ and $q=67,83$, respectively, for nineteen parties, and $s=4$ with $q=67,71,73$ for twenty-one parties. All required parent states are guaranteed by~\cite{HZ}. Applying Lemma~\ref{prop:couple} gives the remaining five parameters.
\end{proof}
The 26 pairs in the table are not directly covered by the preceding two general existence theorems or the fifteen-party interval theorem; the 22 pairs in the original list were already recorded in the earlier public index~\cite{historical}. Reproducing the recurrence of~\cite{P} and including the corresponding $2q$ families of~\cite{P2} as rank-one inputs, the one fifteen-party parameter and twenty seventeen-party parameters listed above (including the four obtained from the rank-60 construction) still do not reach rank one. Table~\ref{tab:five_comparison} compares the joint recurrence using the two references with our five explicit constructions.
\begin{table}[H]\centering\small
\caption{Comparison of the constructions for five specific parameter pairs. The middle column gives the rank upper bound obtained by recurrence from the specified literature inputs, not the actual minimum rank.}\label{tab:five_comparison}
\begin{tabular}{ccc}\toprule
$(N,d)$&Joint recurrence of~\cite{P2,P}&Our construction\\\midrule
$(15,24)$&9&1\\
$(17,732)$&64&1\\
$(17,780)$&27&1\\
$(17,804)$&27&1\\
$(17,852)$&27&1\\\bottomrule
\end{tabular}
\end{table}
This comparison is restricted to the specified inputs and the tensor-product and coupling recurrences, and does not rule out other constructions attaining rank one. We do not claim individual priority for the five nineteen- and twenty-one-party parameters in Table~\ref{tab:points}. If $q\ge R_s$ and $\AME(N+1,q)$ exists, these rank bounds also give the existence of $\AME(N,sq)$.

\Needspace{5\baselineskip}
\begin{theorem}\label{thm:17}
For all integers $d\ge1291$, there exists $\AME(17,d)$.
\end{theorem}
\begin{proof}
In the prime factorization of $d$, multiply prime-power factors equal to $2,4,8$ or $3$ to obtain $s$, and the remaining factors to obtain $q$ (empty products equal one). Then $d=sq$ and $s\in\{1,2,3,4,6,8,12,24\}$. Lemma~\ref{lem:17_ranks} gives the rank bounds in Table~\ref{tab:17}. The odd prime-power factors of $q$ are five, seven, or at least nine, and the even prime-power factors are at least sixteen. For the first two small factors, eighteen-party AME parent states are known (see~\cite{Ball,P,CT}; Appendix~\ref{app:mother17} gives direct circulant graph certificates). The others follow from~\cite{HZ} or Theorem~\ref{thm:even}. Grouping corresponding parties in the tensor product of these parents gives $\AME(18,q)$. Since $d\ge1291$, direct inspection of Table~\ref{tab:17} gives $q\ge\lfloor1290/s\rfloor+1\ge R_s$. Lemma~\ref{prop:couple} covers all the cases with $s>1$; for $s=1$ we project one party of the parent.
\end{proof}
\begin{table}[H]\centering\small
\caption{Dimension decomposition and uniform-state rank bounds for seventeen parties.}\label{tab:17}
\begin{tabular}{rrr}\toprule
$s$&$R_s$&$\lfloor1290/s\rfloor+1$\\\midrule
1&1&1291\\2&64&646\\3&27&431\\4&16&323\\
6&216&216\\8&1&162\\12&60&108\\24&6&54\\\bottomrule
\end{tabular}
\end{table}
In Table~\ref{tab:17}, the rank bound of 216 used for the case $s=6$ determines the sufficient threshold obtained here; the other seven cases satisfy their respective rank requirements for $d\ge1291$. In particular, the rank bound of 60 for $s=12$ ensures that $q\ge108$ is sufficient in that case. Thus the threshold 1291 follows from the combined rank bounds in the table, rather than solely from the rank-60 construction. For $d=1290$, the decomposition above gives $s=6,q=215$, which fails the sufficient condition using rank 216; this does not prove nonexistence. The theorem reduces the sufficient threshold of 1525 in~\cite{P} to 1291. The inputs and recurrence in Appendix H of~\cite{P} do not cover $1308,1356,1380,1428,1452,1500,1524$; even after adding the seventeen-party existence families of~\cite{P2}, these seven entries do not reach rank one, and all are recorded in our earlier public index~\cite{historical}. An alternative derivation for dimensions 1380 and 1500 relies on an eighteen-party ten-dimensional parent state that has not been verified in the sources examined. The comparison does not exclude other sources.

\section{Conclusion}
Using evaluation codes in characteristic two, we establish an existence range for stabilizer AME states in even prime-power dimensions. Algebraic geometry codes and graph encodings give 63 rank bounds for uniform states and corresponding existence families in composite dimensions. Our fifteen-party construction in dimension 24 and seventeen-party construction of rank 60 in dimension 12 yield five specific existence results. Combined with other rank bounds, the fifteen-party sufficient range is $d\ge71$ except $210$, and the explicit sufficient existence threshold for seventeen parties is reduced from 1525 to 1291. These are sufficient conditions; no claim of optimal thresholds is made. Further reducing the ranks of auxiliary uniform states and extending the construction range of self-dual codes are promising approaches to other AME parameters.
 
\section*{Data and code availability}
The paper and appendices provide analytic proofs and fixed construction data. The accompanying offline package contains verification programs, parameter ledgers, SHA-256 manifests, and execution logs. The script \texttt{run\_baseline.sh} reproduces the original archive, and \texttt{run\_new.sh} verifies fixed constructions and parent states added since that archive, together with the joint recurrences for the literature comparisons. The pinned commits and inputs are specified in Appendix~\ref{app:inputs} and~\cite{archive,rankarchive,dec27ame}. Zenodo versions 1.0.7 and 1.0.8~\cite{zenodo107,zenodo108} are historical archives; both attachments of version 1.0.8 were previously downloaded and checked against the published MD5 values, their internal SHA-256 manifests, and the 63 rank-bound records. The fixed attachments and check records are retained; they are not presented as the latest live archive. Their archive dates differ from that of the fixed December 27 record, and the older DOIs do not identify the present complete verification package.
 
\appendix
\renewcommand{\thesection}{\Alph{section}}
\renewcommand{\thesubsection}{\thesection.\arabic{subsection}}
\Needspace{16\baselineskip}
\begin{center}{\Large\bfseries Appendices}\end{center}
\section{Further algebraic-curve constructions and verification}\label{app:curve}
We use the field and divisor notation of Lemmas~\ref{lem:curve} and~\ref{lem:lowfamilies}. We first establish an auxiliary lemma on plane quartics and then give the remaining construction data.

\begin{applemma}\label{lem:quartic_geometry}
Let $X$ be a smooth plane quartic, and $H$ the class of a line section.
If two distinct effective divisors of degree three are linearly equivalent, each is contained in a line section, and the point added to complete the section is the same for both.
In particular, suppose $X/\F_s$, with a bar denoting the $s$-power Frobenius map, acting on geometric point coordinates by $a\mapsto a^s$ and naturally on divisors and divisor classes. If a line section is $A+\bar A$, consisting of four distinct points, with $\deg A=2$, then for any $\F_{s^2}$-rational point $R$, one has $[A-\bar A]\ne[R-\bar R]$, and the negative of that divisor class also cannot equal $[R-\bar R]$.
\end{applemma}
\begin{proof}
Let $B_1,B_2$ be distinct, linearly equivalent effective divisors of degree three. Since $\ell(B_i)\ge2$, Riemann--Roch gives $\ell(H-B_i)=\ell(B_i)-1\ge1$. An effective representative of a degree-one class is unique, since otherwise the curve admits a degree-one map to the projective line. As $H-B_1\sim H-B_2$, the two classes have the same effective representative $P$, so $B_i+P\sim H$, giving line sections.

Suppose a line cuts out \(A+\bar A\) consisting of four distinct points with \(\deg A=2\) and the two parts disjoint. If \([A-\bar A]=[R-\bar R]\), then \(A+\bar R\sim\bar A+R\). The two divisors cannot coincide, and any line containing \(A\) or \(\bar A\) is the original line. Adding the same point to complete the two to line sections would force the divisors to coincide, a contradiction. The negative case follows by interchanging \(A,\bar A\).
\end{proof}
\subsection{Plane quartics}
\begin{applemma}\label{lem:quartic_more}
The following five pairs satisfy $r_N(s)\le s$: $(25,9),\allowbreak(25,11),\allowbreak(27,11),\allowbreak(29,13),\allowbreak(31,13)$.
\end{applemma}
\begin{proof}
\textbf{Case 1.} $s=9$.
Let \(K=\mathbb F_9\) and \(L=\mathbb F_{81}\), and let \(\sigma\) be the $9$-power Frobenius map. Consider the curve \[
C\colon Y^3Z+YZ^3=X^4,\qquad O=(0:1:0).
\] The three partial derivatives have no common projective zero, so this is a smooth plane quartic of genus three. The line at infinity cuts out \(4O\), and adjunction gives \(K_C\sim4O\). The affine functions \(x,y\) have pole orders three and four at \(O\), respectively. The norm \(x^4\) of every \(x\in K\) has three trace preimages \(y\in K\), giving 28 rational points. The sum of all rational points satisfies \(E_0\sim28O\) since \(x^9-x\) has a simple zero at each of the 27 affine points and a pole of order 27 at \(O\).

The tangent at any geometric affine point \(U=(a,b)\) is \(y=b+a^3(x-a)\). With \(x=a+h\), substitution into \(y^3+y-x^4\) gives \(h^3(a^9-a-h)\). The second coordinate of the fourth intersection point is \(b+a^3(a^9-a)=b^9\). Therefore \[
3U+\sigma U\sim4O .
\] This also holds at \(O\). Hence \(\sigma\) acts on the geometric degree-zero divisor class group as multiplication by \(-3\). If \(U\in C(L)\), apply the relation again to \(\sigma U\) and subtract to obtain \(2U\sim2\sigma U\). For any point \(V\), Riemann--Roch gives \(\ell(2V)=\ell(K_C-2V)=1\) because the tangent line through \(V\) is unique. Consequently \(U=\sigma U\), that is, \(C(L)=C(K)\).

Take \(R=(0,0),S=(1,2)\) and \(E=E_0-R-S\). In \(L=\mathbb F_3[t]/(t^4+t+2)\), denote by \([n]\) the element encoded by the ternary digits of \(n\), from least to most significant, as polynomial coefficients. Put \[
p(x)=[8]x^2+[3]x,\quad m(x)=x^2+2x+[6].
\] Direct expansion gives \[
p(x)^3+p(x)-x^4=[8]^3 x(x-1)m(x)^2 .
\] The quadratic \(m\) has no root in \(L\), as can be checked by substitution of all 81 elements. Let \(A\) be the sum of the points \((x,p(x))\) corresponding to the two roots. It is defined over \(L\) and its support is disjoint from \(E_0\). Since \(y-p(x)\) has a pole of order six at \(O\), its divisor is \(R+S+2A-6O\).

Let \(D=17O-A\) and \(d=[D-15O]=[2O-A]\). Then \(2d=[R+S-2O]\). If \(4d=0\), then \(2R+2S\sim4O\) would be a line section in the canonical linear system. However, the tangent at \(R\) cuts out \(4R\), a contradiction. From \(\sigma d=-3d\), we obtain \[
[D-\sigma D]=4d\ne0,\qquad D+\sigma D\sim32O-R-S\sim E+K_C .
\]

Choose the local parameter $u=x/y$ at $O$, with evaluation coordinate $(u^{17}f)(O)$; the other 25 points use ordinary evaluation. A basis of $\mathcal L(17O)$ consists of the 15 monomials $x^iy^j$ satisfying $3i+4j\le17$ and $0\le j<3$. Since $u^3x,u^4y$ both equal one at $O$, the last coordinate is the coefficient of the monomial of pole order 17. Imposing $f(x,p(x))\equiv0\bmod m(x)$ gives $\mathcal L(D)$. Since $C(L)=C(K)$ and $[D-\sigma D]\ne0$, the exclusion condition in~\eqref{eq:div} holds. We have $\deg D=15$ and $\ell(D)=13$.

Lemma~\ref{lem:curve} gives a code $[26,13,\delta]_{81}$ with $\delta\ge13$, so $r_{25}(9)\le9$.

\textbf{Case 2.} $s=11$.
Take \(t^2=7\), \(L=\mathbb F_{11}(t)\), and \(\bar t=-t\). Consider \[
C_{11}\colon X^4+Y^4+Z^4+X^2Y^2+Y^2Z^2+8Z^2X^2=0 .
\] In characteristic different from two, the displayed quartic with mixed-term coefficients \(a,b,c\) has no singularities if all of \(4-a^2,4-b^2,4-c^2,4+abc-a^2-b^2-c^2\) are nonzero. For each possible number of nonzero coordinates, dividing the partial derivatives corresponding to nonzero coordinates by those coordinates yields a linear system in their squares, whose relevant principal minors are nonzero. Here \(a=b=1,c=8\) meets the conditions.

In affine coordinates each of the following seven lines contains four distinct rational points, with the sets pairwise disjoint: \[
y=1,4,7,10,0,\qquad x=5,6 .
\] Direct evaluation verifies that these are all the rational points. Their sum satisfies \(E_0\sim7H\).

On the line \(y=3\), the equation is \(x^4+6x^2+3=0\) with four distinct roots \(\pm1\pm t\). Write
\[
 A=(1+t,3)+(-1+t,3).
\]
Then \(A+\bar A\sim H\), with disjoint supports. Since \(7\) is a nonsquare modulo 11, all four points are defined over the quadratic extension but not the base field.

\textbf{Length 26.} Let \(R=(2,7),S=(3,1),Q=(6,5)\). The line \(2x+4y+1=0\) is tangent at \(Q\) and passes through \(R,S\), so it cuts out \(R+S+2Q\). Let \[
E=E_0-R-S\sim6H+2Q,\qquad D=4H+Q-A.
\] Then \(D+\bar D\sim7H+2Q\) and \([D-\bar D]=-[A-\bar A]\), with the exclusion for the second condition following from Lemma~\ref{lem:quartic_geometry}. The generator matrix uses the equivalent divisor \(5H-Q-R-S-A\).

\textbf{Length 28.} Let \(E=E_0\) and \(P=(t,2)\). Take \[
D=4H+P-\bar P .
\] If the second condition failed, we would have \(2P+\bar R\sim2\bar P+R\). These two divisors are distinct, so the two tangent lines would have a common completing point on the curve. The tangents at \(P\) and \(\bar P\) are \(\pm8tX+9Y+3Z=0\), respectively. Their intersection \((0:3:-9)\) is not on the curve, since the quartic evaluates to \(1\pmod{11}\) at that point, a contradiction. The first condition follows from \(D+\bar D\sim8H\). Since the section cut out by \(y=2\) is \(P+\bar P+(5,2)+(6,2)\), the evaluation can use \(5H-2\bar P-(5,2)-(6,2)\).

\textbf{Case 3.} $s=13$.

Take \(t^2=5\), \(L=\mathbb F_{13}(t)\), and \(\bar t=-t\). Consider the smooth Fermat quartic \[
C_{13}\colon X^4+Y^4+Z^4=0 .
\] Its affine rational points are exactly the two Cartesian products \[
\{2,3,10,11\}\times\{4,6,7,9\},\qquad
\{4,6,7,9\}\times\{2,3,10,11\}.
\] Indeed, the nonzero fourth powers are \(1,3,9\), and a sum equal to \(-1\) can only use \(3\) and \(9\). There are no rational points at infinity. Grouping by the second coordinate gives the sum of all 32 points as \(E_0\sim8H\).

\textbf{Length 32.} The line \(y=0\) cuts out \(A+\bar A\), where \(A=(t,0)+(5t,0)\). All four points are distinct. Let \[
E=E_0,\qquad D=5H-A .
\] Then \(\deg D=18\) and \(D+\bar D\sim9H\). Lemma~\ref{lem:quartic_geometry} shows that~\eqref{eq:div} holds. Lemma~\ref{lem:curve} gives $r_{31}(13)\le13$.

\textbf{Length 30.} Write \[
U=(6,3),\quad V=(11,7),\quad P=(4-4t,4+2t),\quad Q=(t,0).
\] The line \(x+2y+1=0\) cuts out \(U+V+P+\bar P\), as verified by the polynomial \(4(y-3)(y-7)(y^2+5y-4)\) obtained by substitution. The line \(x=t\) cuts out \(4Q\). Take \[
E=E_0-U-V,\qquad D=4H+P+Q-\bar Q .
\] Therefore \(D+\bar D\sim8H+P+\bar P\sim E+H\). The program uses \(6H-U-V-\bar P-3Q-\bar Q\) to represent the same divisor class.

We now prove the second condition in~\eqref{eq:div}. If \([D-\bar D]=[R-\bar R]\), then \[
P+2Q+\bar R\sim \bar P+2\bar Q+R.
\] Take the line through \(P,\bar R\) (the tangent if they coincide), and let \(B\) be the remaining effective divisor of degree two, so \(P+\bar R+B\sim H\). Using \(4Q\sim H\) gives \[
2Q+B+\bar P+2\bar Q+R\sim 2H.
\] The restrictions of plane quadratic forms to the curve span a six-dimensional space, equal in dimension to \(\ell(2H)\); hence this effective divisor is cut out by a conic. Write \(\bar P=(u,v)\). The tangents at \(Q,\bar Q\) are \(x=t,-t\), respectively, so the quadratic vanishes at both points along with its derivatives in the \(y\) direction. Thus the affine quadratic must have the form \(a(x^2-5)+b y^2\). It must also pass through \(\bar P\), whose second coordinate is nonzero, so a nonzero quadratic must have \(a\ne0\). After normalization, the only possible equation is \[
x^2-5+c y^2=0,\qquad c=(5-u^2)/v^2 .
\] Direct substitution gives \(c\ne0\) and \(1+c^2\ne0\). Substituting into the quartic gives \(y^2((1+c^2)y^2-10c)=0\). The intersection divisor is exactly \(2Q+2\bar Q\) together with the four distinct points \((\pm u,\pm v)\). Removing the prescribed \(\bar P\) forces \(B\) to consist of two of \((-u,v),(u,-v),(-u,-v)\). The three lines through pairs of those points are \(x=-u\), \(y=-v\) and \(vx+uy=0\). Direct substitution shows that \(P\) belongs to none of these lines, contradicting the collinearity of \(P+B\).

The divisors above satisfy Lemma~\ref{lem:curve}, yielding the remaining four rank bounds. See~\cite{Top,Stichtenoth} for background on quartic curves.
\end{proof}

\subsection{Genus-four curves in odd characteristic}\label{app:newodd}
\begin{applemma}\label{lem:odd_more}
All 15 parameter pairs listed in Table~\ref{tab:newodd} satisfy $r_N(s)\le s$.
\end{applemma}
\begin{proof}

Let $I$ be the sum of the two points at infinity. With the notation of Lemma~\ref{lem:curve}, all fixed curves below are smooth projective models of $y^2=f(x),z^2=g_0(x)$. The two monic cubics are coprime and squarefree, so their square classes are independent in the square-class group of the geometric rational function field. Each of the seven branch values has two geometric points of ramification index two above it; hence the genus is four and $(dx/(yz))=3I$. The sum of points in an ordinary completely split rational fiber is linearly equivalent to $2I$. Let $B$ denote the sum of the reduced point divisors of the chosen split finite branch fibers. If there are $b$ such fibers, then $\deg B=2b$ and $2B\sim2bI$. Both points at infinity are rational. The triples in the table specify the three coefficients after the leading coefficient of each monic cubic.
\begin{table}[H]\centering\small
\caption{Further curves in odd characteristic and their verification fields}\label{tab:newodd}
\begin{tabular}{rrllll}
\toprule $s$&$N$&$f$&$g_0$&$i^2$&$t^2$\\\midrule
11&31&$(0,1,3)$&$(3,0,10)$&$-1$&$1+i$\\
19&47&$(2,12,11)$&$(0,0,5)$&$-1$&$1+i$\\
23&55&$(0,1,10)$&$(2,12,3)$&$-1$&$2+i$\\
27&59,61,63&$(19,2,26)$&$(0,2,9)$&$-1$&$b+i$\\
31&71&$(11,4,3)$&$(0,29,6)$&$3$&$1+i$\\
37&79&$(7,6,16)$&$(0,0,2)$&$2$&$i$\\
37&81&$(0,15,0)$&$(27,36,13)$&$2$&$i$\\
41&85&$(25,8,26)$&$(0,1,20)$&$3$&$i$\\
43&91&$(0,37,4)$&$(8,10,0)$&$2$&$1+i$\\
47&95&$(6,33,46)$&$(0,1,38)$&$5$&$1+i$\\
49&99,101&$x^3+2$&$(x+1)^3+5$&$2+i_0$&$i$\\
53&107&$(3,11,49)$&$(0,40,25)$&$2$&$i$\\
\bottomrule
\end{tabular}
\end{table}
The encoding of the base field for $s=27$ is as in the main text; other prime-order fields use the natural encoding. For $s=49$, take $i_0^2=-1$, $i^2=2+i_0$ and $t^2=i$, and encode by base-seven coefficients in the basis $1,i_0,i,i_0i,t,i_0t,it,i_0it$. The remaining rows use four base-$s$ digits in the basis $1,i,t,it$. Irreducibility of the extension polynomials can be checked by the quadratic nonresidue criterion; the fixed programs construct the entire finite-field arithmetic tables.

\paragraph{Evaluation divisors and norms.}
First consider the split-branch constructions for $s=19,23,27,31,37$ ($N=79$), $47,53$. The respective branch abscissae $r$ are $18,21,22,29,10,42,34$. Take
\[
 H=(x-r)(c_0+c_1x+c_2x^2+c_3z)+y(c_4+c_5x+c_6z).
\]
The fixed coefficient vector $c$, sum of five points $W$, and point $U$ are specified in Tables~\ref{tab:oddcoeff} and~\ref{tab:oddpoints}. The divisor $W$ counts each of its base-field points once; the program checks the nonbranch zeros and the double zeros at base-field points. Since $c_2\ne\pm c_6$, the pole order of $H$ at both points at infinity is exactly six, and $H$ vanishes on $B$. The total degree of the zeros, counted with multiplicity, is twelve. Hence
\[
 (H)=B+W+\sigma W-6I,\qquad W+\sigma W\sim4I+B.
\]
For the corresponding maximum length in the table (64 for $s=27$), let $E$ be the sum of all base-field rational points; then $E\sim(h-1)I+B$. Set
\[
 D=\frac{h-2}{2}I+W+U-\sigma U .
\]
Here $h$ is even. Direct calculation gives $\deg D=h+3$ and $D+\sigma D\sim E+3I$. For $s=27,N=59$, take as $E$ the sum of any fourteen ordinary split fibers, $B$, and $I$ (60 points in total), using the same formula with $h=30$. For $N=61$, take any fifteen ordinary split fibers and $I$ (62 points), and put $D=17I+L_1-\sigma L_1+L_2-\sigma L_2$, with $L_1=(375,170,662),L_2=(0,135,3)$. In this case $E\sim31I$, and the norm class is $34I$. Thus each of the three lengths meets the required divisor-class relation and degree condition.

For $s=11$, take all 32 base-field rational points. Let $B$ be the sum of the two points over $x=3$; then $E\sim15I+B$. Write $P=(41,28,8)$, $U=(34,36,2)$, $V=(51,77,42)$, and let $T$ be the sum of $(1,7,5),(6,7,9),(7,1,7),(9,9,6)$. The function
\[
 H=(x-3)(x+x^2+2z)+(9+4x+5z)y
\]
has pole order six at each point at infinity. The program verifies that it vanishes on $P,\sigma P$, $B$, and $2T$ with the specified multiplicities, so $P+\sigma P+2T+B\sim6I$. Take
$D=7I+P+T+U-\sigma U+V-\sigma V$; it has degree 19 and norm class $20I-B\sim18I+B=E+K_X$.

For $s=41$ or $s=37,N=81$, no point over a finite branch value is rational over the base field. The sums of all base-field points are linearly equivalent to $43I,41I$, respectively. Take $D=23I+U-\sigma U+V-\sigma V$ or $D=22I+U-\sigma U+V-\sigma V$, with $(U,V)$ equal to $((474,163,1422),(242,956,856))$ or $((463,1167,530),(365,881,1106))$, respectively. In both cases $[D-\sigma D]$ equals $[2U+2V-2\sigma U-2\sigma V]$, and the degree and norm conditions hold.

For $s=43$, the divisor $B$ arises from $x=0,2,3$, and $E\sim43I+B$. Take
\[
 H=x(x-3)((x-2)(c_0+c_2x)+c_1y)
   +z((x-2)(c_3+c_4x)+y(c_5+c_6x)).
\]
The data $c,W,U$ are again listed in Tables~\ref{tab:oddcoeff} and~\ref{tab:oddpoints}. At each point at infinity, $x$ has pole order two, while $y,z$ have pole order three. The leading terms of $x^4$ and $xyz$ together give the coefficients $c_2\pm c_6$ at the two points, taking the constant term of $u^3y$ to be one. Since $c_2=15,c_6=42$ and $c_2\ne\pm c_6$, the pole order at both points at infinity is exactly eight. The function $H$ vanishes on $B$ and at the five points and their conjugates. Thus $(H)=B+W+\sigma W-8I$ and hence $W+\sigma W\sim2I+B$. Take $D=22I+W+U-\sigma U$; its degree is 49 and norm class $46I+B$ as required.

For $s=49$, the two cubics are distinct and irreducible over the base field (they have no root over $\F_7$ and remain irreducible over its quadratic extension). Thus the argument in Case 2 of Appendix~\ref{app:rankdetail} shows that the Jacobian point group has odd order. The abscissas on the elliptic quotients are $x,x+1$, respectively. For the target $\delta$, choose the three pushforward components $L_1=(7,1470),L_2=(7,2058),[Q-\sigma Q]$, with $Q=(112,1479)$. The quadratic extension uses the encoding in the preceding table. The abscissas of $L_1,L_2$ are in the base field, and their ordinates belong to the quadratic extension but not the base field. The elliptic curve equations imply $\sigma L_i=-L_i$, hence $\sigma\delta=-\delta$. There are 102 base-field points. For $2h=100$ and $2h=102$, respectively, choose as $E$ the sum of the corresponding number of distinct base-field rational points. The inverse of multiplication by two, $[2]$, used in Case 2 of Appendix~\ref{app:rankdetail} gives, for each length, a divisor satisfying $\deg D=h+3$ and $D+\sigma D\sim E+K_X$, with difference class $\delta$ in both cases.

\begin{table}[H]\centering\small
\caption{Coefficients $c=(c_0,\ldots,c_6)$ of the fixed function $H$ and the point $U$ in the divisor.}\label{tab:oddcoeff}
\begin{tabular}{rrll}\toprule
$s$&$N$&$c$&$U$\\\midrule
19&47&$(15,3,9,14,13,14,0)$&$(84,358,73)$\\
23&55&$(17,1,2,11,13,19,14)$&$(259,110,17)$\\
27&59&$(12,18,22,4,23,26,26)$&$(305,302,105)$\\
31&71&$(18,30,25,3,2,25,27)$&$(383,611,348)$\\
37&79&$(1,30,22,18,35,11,4)$&$(309,447,564)$\\
43&91&$(28,31,15,36,23,38,42)$&$(462,551,1781)$\\
47&95&$(11,11,42,5,7,46,40)$&$(1101,333,824)$\\
53&107&$(18,33,41,6,31,3,8)$&$(265,491,2681)$\\
\bottomrule\end{tabular}\end{table}
\begin{table}[H]\centering\small\setlength{\tabcolsep}{4pt}
\caption{Fixed point coordinates for the effective divisor $W=P_1+\cdots+P_5$ (two rows per parameter pair).}\label{tab:oddpoints}
\begin{tabular}{rrlll}\toprule
$s$&$N$&$P_1$&$P_2$&$P_3$\\
&&$P_4$&$P_5$&\\\midrule
19&47&$(4,76,152)$&$(7,2,5)$&$(16,17,4)$\\
&&$(108,102,108)$&$(114,23,339)$&\\
23&55&$(31,48,463)$&$(31,504,463)$&$(42,528,117)$\\
&&$(67,182,277)$&$(120,315,484)$&\\
27&59&$(0,135,6)$&$(37,526,159)$&$(45,436,566)$\\
&&$(309,274,53)$&$(310,595,53)$&\\
31&71&$(68,383,693)$&$(165,363,433)$&$(269,489,218)$\\
&&$(273,720,884)$&$(383,381,644)$&\\
37&79&$(5,185,33)$&$(19,28,4)$&$(264,167,1018)$\\
&&$(312,1000,749)$&$(599,280,607)$&\\
43&91&$(250,74,1120)$&$(508,1712,1117)$&$(519,1782,1177)$\\
&&$(906,1161,1285)$&$(943,1548,1718)$&\\
47&95&$(27,15,14)$&$(63,1769,1471)$&$(134,673,1614)$\\
&&$(221,853,1583)$&$(1006,999,911)$&\\
53&107&$(359,2684,2129)$&$(440,1573,1446)$&$(522,1387,1362)$\\
&&$(800,363,543)$&$(957,2603,1167)$&\\
\bottomrule\end{tabular}\end{table}
\paragraph{Verification of the second condition in~\eqref{eq:div}.}
Except for $s=49$, each displayed $D-\sigma D$ is linearly equivalent to $A-\sigma A$. Specifically, set $A=P+2U+2V$ for $s=11$, $A=2U+2V$ for $s=41$ or $s=37,N=81$, $A=2L_1+2L_2$ for $s=27,N=61$, and $A=W+2U$ otherwise. Enumerate the effective divisors $R$ of degree two, testing equality of the classes on the two elliptic quotients as a necessary condition. For $s=11$, the program performs elimination on all candidates directly. Put $T'=A+\sigma R$. Complete each finite point of $\sigma T'$ to its abscissa fiber, including ramification multiplicities, and each point at infinity to $I$. This produces $C\sim mI$ such that $Z=T'-\sigma T'+C$ is effective of degree $2m$. Equality of divisor classes would imply that some nonzero function in $\mathcal L(mI)$ vanishes on $Z$ with the prescribed multiplicities. A basis is given by
\[
 x^j y^a z^b,\quad j\ge0,\quad a,b\in\{0,1\},\quad 2j+3a+3b\le m .
\]
The affine curve is smooth, so its coordinate ring is normal and contains all functions with poles only at infinity. That ring has $1,y,z,yz$ as an $F[x]$-basis. Two terms of equal pole order have leading coefficients with the same relative sign at one point at infinity and opposite relative signs at the other, so they cannot cancel simultaneously at both. Thus the listed functions form a basis. At an unramified point use $x-x(P)$ as local parameter; at a branch point use the vanishing coordinate $y$ or $z$. At infinity choose a local parameter $u$ such that $x=u^{-2}$, with the constant term of $u^3y$ equal to one (the program for dimension eleven uses $u=x/y$). Taylor coefficients to the required multiplicities, with sections at infinity multiplied by $u^m$, give finite-field matrices. The fixed programs verify full column rank in every case, eliminating all candidates retained by the necessary conditions. The case of dimension 49 uses the six-point criterion on the genus-two quotient from the main text. The total count of degree-two effective divisors is checked against $(\#X(\F_{s^2})^2+\#X(\F_{s^4}))/2$.

\begin{table}[H]\centering\small\setlength{\tabcolsep}{4pt}
\caption{Complete enumeration of degree-two effective divisors and verification of the second condition in~\eqref{eq:div}. Here $a=\#X(\mathbb F_{s^2})$ and $b=\#X(\mathbb F_{s^4})$. Candidates are counted after projection filtering; an asterisk indicates direct verification of all divisors. No candidates remain in any row.}\label{tab:newodddata}
\begin{tabular}{rrrrrr}\toprule
$s$&$N$&$a$&$b$&$(a^2+b)/2$&Candidates\\\midrule
11&31&104&15040&12928&12928$^*$\\
19&47&308&130832&112848&756\\
23&55&452&281200&242752&883\\
27&59,63&616&532288&455872&1496\\
27&61&616&532288&455872&1232\\
31&71&810&925434&790767&1651\\
37&79&1208&1872480&1665872&2231\\
37&81&1178&1873962&1630823&2467\\
41&85&1520&2830000&2570200&2665\\
43&91&1618&3420138&3019031&2966\\
47&95&2004&4883568&4449792&3666\\
49&99,101&2118&5763846&5124885&3900\\
53&107&2502&7887210&7073607&4184\\
\bottomrule\end{tabular}
\end{table}
The counts are obtained using the finite-field elimination described above, and the fixed programs allow independent verification by local dimension and code length. Lemma~\ref{lem:curve} gives all 15 rank bounds.
\end{proof}

\subsection{Genus-four curves in characteristic two}\label{app:morecurves}
\begin{applemma}\label{lem:even_more}
For $(N,s)\in\{(39,16),(67,32),(69,32),(41,16),(43,16)\}$, we have $r_N(s)\le s$.
\end{applemma}
\begin{proof}

We use the quotient maps, divisor-class equations, and encodings of Cases 2 and 3 in Appendix~\ref{app:rankdetail}.
\paragraph{$s=16$, $N=39$; $s=32$, $N=67$.}
For the first pair, use the base field of size sixteen and its quadratic extension as above, and take $F'=F[j]/(j^2+j+128)$. For the second use $\F_2[b]/(b^5+b^2+1)$, $F=\F_{32}[t]/(t^2+t+1)$, and $F'=F[j]/(j^2+j+t)$. Respectively, take
\[
\begin{array}{c|cc}
s&f&g_0\\\hline
16&15x^3+8&15x+5/x\\
32&x^3+7x+1&6x+1/x+1
\end{array}
\]
The encodings for the two base fields are as above; in the quartic extension, $u+s^2v$ encodes $u+vj$. Above zero there are two $F$-rational points $A,B$, while above infinity there is the unique point $I$. By the conductor--discriminant formula~\cite{Stichtenoth,WS}, the different exponent of each point above zero is two and that above infinity is ten. Thus $(dx)=2A+2B+2I$, and both curves have genus four. Let $S$ be the sum of all ordinary base-field fibers. Its degree is 40 or 68, respectively, and $S\sim2hI$. Both $A+B$ and $I$ are defined over the base field. Hence $D_0=[A+B+(h+1)I]$ satisfies $D_0+\sigma D_0=[2A+2B+(2h+2)I]=[S+K_X]$ and $D_0-\sigma D_0=0$.

The three quotients are the elliptic curves $E_1$ and $E_2$ (using $Z=xz$) and the genus-two curve $Y$ (using $V=x(y+z)$). Choose the target $\Phi(D-\sigma D)=(L_1,L_2,2[Q-\sigma Q])$:
\[
\begin{array}{c|ccc}
s&L_1&L_2&Q\\\hline
16&(14,22)&(1,26)&(30,230)\\
32&(4,44)&(0,0)&(32,32)
\end{array}
\]
In the dimension-sixteen row, the first two points are killed by three and five, respectively, and are anti-invariant under Frobenius. The third component belongs to $4G_3$: on
$Y: V^2+xV=15x^5+15x^3+8x^2+5x$
take $p(x)=194x^2+245x+136$. Direct substitution gives
\[
p^2+xp+15x^5+15x^3+8x^2+5x=(x+30)(15x^4+(194+15)x^2+(136+5)).
\]
The bracketed polynomial is a square with nonzero constant term, and $p(30)=230$, so $(V+p)=Q+2C-5W$, where $C$ is an effective divisor of degree two and $W$ is the point at infinity. It follows that $2[Q-\sigma Q]\in4G_3$. For the dimension-32 row, the elliptic quotients have 41 and 42 base-field points and $|G_1|=25, |G_2|=24$. The latter quotient has only one nonzero two-torsion point $(0,0)$, and its Sylow 2-subgroup in the group of order 24 is cyclic of order eight. Thus the point belongs to $4G_2$. The genus-two quotient has 52 and 968 points over the base field and its quadratic extension, giving Frobenius polynomial $T^4+19T^3+152T^2+608T+1024$ and therefore $|G_3|=550$, with $2G_3=4G_3$. Hence both target tuples are attainable.

Enumerate the degree-two effective divisors as above. After filtering by the elliptic projections, 700 and 1510 candidates remain, respectively. Equality in the third projection requires
\[
 U+V_0+\iota\sigma U+\iota\sigma V_0+2\iota Q+2\sigma Q\sim8W,
\]
where $U,V_0$ denote the two image points. After removing full fibers, retain a candidate when $r=0$. For degrees $2r=2,4$, use the polynomial criterion above; for $2r=6,8$, test the evaluation matrix of the basis $1,x,\ldots,x^r,V,xV,\ldots,x^{r-3}V$ at the remaining points with multiplicities for full column rank. For $x\ne0$, $x-x_0$ is a local parameter, and Taylor coefficients follow recursively from the quotient curve equation. The fixed programs \texttt{check.cpp} and \texttt{verify32.cpp} exclude every remaining candidate, giving the two rank bounds. The point counts over the base, quadratic, and quartic fields are $(41,223,65471)$ and $(69,951,1053231)$, respectively.

\paragraph{$s=32$, $N=69$.}
Use the dimension-32 field above with $f=31x+18/x+1$ and $g_0=2x+18/(x+1)$. Above zero and one lie effective divisors $A,B$ containing two points each, and above infinity is $I$. Since $(dx)=2A+2B-2I$, the genus is four. There are 71 base-field points; take all except $I$, giving $S\sim68I+A$. The three quotients are
\[
\begin{aligned}
E_1:&\ Y^2+xY=31x^3+x^2+18x,\\
E_2:&\ Z^2+wZ=2w^3+2w^2+18w,\quad w=x+1,\\
H:&\ V^2+uV=(29x+1)u^2+18u,\quad u=x(x+1).
\end{aligned}
\]
Put $T_1=[A-2I]$ and $T_2=[B-2I]$. By the divisors of $x$ and $x+1$ and separability of the covering, these are independent two-torsion elements: no nontrivial square-class product $x^e(x+1)^f$ in the geometric rational function field becomes a square in a separable extension. Also $\Phi T_i=0$. Both are contained in $2\ker(1+\sigma)$ (all kernels below are taken on the Jacobians' groups of $F$-rational points). The element $T_1$ comes from the subgroup of $E_1$ with $\sigma U=-U$; this group has order 24 and its sole nonzero two-torsion point is twice an element of the group. The element $T_2$ comes from the quadratic twist $V'^2+uV'=29xu^2+18u$ of $H$, with $V=V'+tu$. For $p=16x^2+22x+6$, we have
\[
p^2+up+29xu^2+18u=(x+1)(29x^4+(29+16+22)x^2+6^2).
\]
Thus $(V'+p)=R'+2C-5W'$, where $R'$ is the branch point over one and $C$ is a degree-two effective divisor defined over the base field. Hence $[R'-W']$ is twice a class in that group, and the twist isomorphism and pullback give a class satisfying $2U_2=T_2$.

Choose $P=(714,482)\in E_1(F)$ and $Q=(7,249)\in E_2(F)$. The group laws give $P+\sigma P=(0,0)$ and $Q+\sigma Q=O_2$, with doubled differences $(15,480),(4,138)$, respectively. Take $D_0=[A+B+34I]+\Psi(P,Q,0)$. Since $S+K_X\sim3A+2B+66I$ and $\Psi(P+\sigma P,Q+\sigma Q,0)=T_1$, its norm is $[2A+2B+68I]+T_1=[S+K_X]$; the pushforward of its difference class is $((15,480),(4,138),0)$. Choose $2U_i=T_i$ with $U_i\in\ker(1+\sigma)$. The four conjugate-difference classes of $D_0+eU_1+fU_2$ for $e,f\in\{0,1\}$ differ pairwise by $T_1,T_2$ or $T_1+T_2$; they are distinct and have identical projections. Enumerating the sums of two points in $X(F)$ and the degree-two closed points, testing the two elliptic projections, and checking whether the two-point divisor on $H$ is linearly equivalent to its conjugate (equal or both hyperelliptic fibers), gives just four candidate effective divisors of degree two:
\[
\begin{aligned}
R_1&=(2,39,60)+(6,55,61),\\
R_2&=(6,55,60)+(29,38,62),\\
R_3&=(11,54,53)+(29,38,63),\\
R_4&=(305,699,860)+(312,687,839).
\end{aligned}
\]
We show that the conjugate-difference classes of the final two candidates agree on $X$. Let $L=R_3+\sigma R_4$, $M=R_4+\sigma R_3$, and let $d(x)$ be the product of the four linear factors for the abscissae $11,29,305,312$. Using $Y=xy$ and $Z=(x+1)z$, take
\[
\begin{aligned}
B_0={}&458+876x+492x^2+649x^3+10x^4\\
 &+(57+51x+4x^2)Y+(14+45x+16x^2)Z+YZ.
\end{aligned}
\]
The function $B_0\in\mathcal L(16I)$ is nonzero. Direct substitution and first-derivative checks show that, on the four indicated fibers, it vanishes at every point outside the support of $L$, with multiplicity at least two at the four points of $M$. Thus it has exactly sixteen zeros counted with multiplicity. Hence $(B_0/d)=M-L$, or $[R_3-\sigma R_3]=[R_4-\sigma R_4]$. The four candidates yield at most three classes $[R-\sigma R]$, so at least one of the four distinct attainable classes cannot be represented as the conjugate difference of an effective divisor of degree two. The general evaluation criterion completes the proof. The full fixed input and finite substitution program are in the \texttt{AME\_69\_1184} directory.

\paragraph{$s=16$, $N=41,43$.}\label{app:newbinary}
Use the dimension-sixteen field encoding and quartic extension $F[j]$, where $j^2+j=128$. Take
\[
 y^2+y=7x+1/x,\qquad z^2+z=6(x+1)+1/(x+1).
\]
The right-hand sides of the defining equations of the three nontrivial quadratic Artin--Schreier subextensions all have a simple pole at infinity. By the ramification and different formulas~\cite{WS,Stichtenoth}, the different exponent at the unique point $I$ above infinity is six. Each point above $x=0,1$ has different exponent two; the two base-field points above each of those values give the respective divisors $B_0,B_1$. Hence $(dx)=2B_0+2B_1-2I$ and $g=4$. Set $Y=xy,Z=(x+1)z$. At $x=7$ both right-hand sides have double zeros; the two points with $y=0$ (or $z=0$) form the degree-two effective divisor $R_0$ (or $R_1$). Computing the zero and pole orders pointwise gives
\[
 (Y)=B_0+2R_0-6I,\qquad (Z)=B_1+2R_1-6I.
\]
We also have $2B_i\sim4I$. The fixed programs count 45 base-field points, comprising ten ordinary completely split fibers, $B_0,B_1,I$.

For $N=41$, let $T$ be the sum of $(135,242,144),(227,80,133),(231,118,233)$, take $P=(7,0,0),Q=(15,12,6)$ and $U=(28,170,192)$. Let $E$ be the sum of all 45 base-field rational points except $I,P,Q$, so $\deg E=42$. Then
$E+K_X\sim58I-2R_0-2R_1-P-Q$.
The function $x^2+14x+10+7Y+4Z$ has pole order exactly eight. The program verifies eight distinct zeros, yielding
$T+\sigma T+P+Q\sim8I$.
Consequently,
\[
 D=25I-R_0-R_1+T+U-\sigma U
\]
has degree 24 and satisfies $D+\sigma D\sim E+K_X$.

For $N=43$, put $P'=(15,12,7)$ and let $E$ be the sum of all base-field rational points except $P'$, so $\deg E=44$. Then $E+K_X\sim59I-2R_0-2R_1-P'$. Take $T'$ to be the sum of $(18,134,252),(149,121,156)$, with $U'=(135,242,145),V'=(14,20,25)$. Put $W=Z+6Y$. Using $7\cdot6^2=6$ gives
\[
 W^2+(x+1)W=((6^2+6)x+6)Y+
 6(x+1)^3+(x+1)+6^2(7x^3+x)
\]
Since $v_I(x)=-4$, $v_I(Y)=-6$ and $6^2+6\ne0$, the first term on the right has pole order exactly ten. The highest-degree terms of the polynomial part cancel, so that part has degree at most two and pole order at most eight. Hence the right-hand side has pole order ten. On the left, a pole order of $W$ greater than four makes $W^2$ the dominant term, whereas a pole order at most four gives pole order at most eight. Consequently $W$ has pole order exactly five. The function $9x+7+W$ has pole order five; the program verifies its five zeros, giving $T'+\sigma T'+P'\sim5I$. Take
\[
 D=27I-R_0-R_1+T'+U'-\sigma U'+V'-\sigma V' ,
\]
which has degree 25 and norm class $59I-2R_0-2R_1-P'$.
For both lengths, $[D-\sigma D]=[A-\sigma A]$, where $A$ is $T+2U$ or $T'+2U'+2V'$, respectively. Both divisors satisfy the first condition in~\eqref{eq:div}.

Here the Riemann--Roch space $\mathcal L(mI)$ is spanned by the functions $1,Y,W,YW$ multiplied by $x^j$, whose corresponding pole orders $0,6,5,11$ plus $4j$ do not exceed $m$. The four pole orders are distinct modulo four, and within each class the pole orders after multiplication by $x^j$ are different. Hence the functions are linearly independent, and their numerical semigroup of pole orders has exactly the gaps $1,2,3,7$. As the genus is four, the Weierstrass gap theorem~\cite{Stichtenoth} implies that they form a basis. All finite branch points are rational over the base field. The programs therefore first cancel base-field rational points (including infinity and branch points) from the divisor difference and then clear the remaining negative coefficients by completing ordinary four-point fibers. At these unramified points they use $x-x(P)$ as local parameter, recursively compute Taylor coefficients via the Artin--Schreier equations, and check the evaluation matrix with multiplicities for full column rank. The two programs \texttt{AME41\_368.cpp} and \texttt{AME43\_368.cpp} both count $45,189,66429$ points over the base, quadratic and quartic fields, respectively, and each verifies all $(189^2+66429)/2=51075$ effective divisors of degree two. No candidate remains unexcluded. Lemma~\ref{lem:curve} yields the two desired rank bounds.
\end{proof}

\subsection{Detailed proofs of the curve constructions for the 63 rank bounds}\label{app:rankdetail}
We provide the analytic derivations and fixed data for the first three cases of Lemma~\ref{lem:lowfamilies}. The remaining six pairs in Table~\ref{tab:families} have already been proved in Case 4 of that lemma.
\begin{proof}
\Needspace{5\baselineskip}\medskip\noindent\textbf{Case 1.} $(N,s)\in\{(23,8),(25,9),(25,11),(27,11),(29,13),(31,13)\}$.

We first consider $(N,s)=(23,8)$.
Let \(K=\mathbb F_8\) and \(L=\mathbb F_2[t]/(t^6+t+1)\). The notation \([b]\) denotes the field element whose polynomial coefficients are the binary digits of the integer, from least to most significant; a bar denotes the $8$-power Frobenius map.

Over \(K\), take the Klein quartic

\[
C\colon X^3Y+Y^3Z+Z^3X=0 .
\]

The three points on the coordinate axes are nonsingular. When all three coordinates are nonzero, simultaneous vanishing of the three partial derivatives would force the three monomials to be equal and nonzero. In characteristic two their sum is nonzero, a contradiction. Hence the curve is geometrically smooth and, by B\'{e}zout's theorem, geometrically irreducible; its genus is three. By the adjunction formula for plane curves, a line section is a canonical divisor. For any point \(R\), Riemann--Roch gives

\begin{equation}
\ell(2R)=\ell(K_C-2R)=1 .\label{eq:klein2}
\end{equation}

The final equality holds because the tangent line is the only line through \(R\) having intersection multiplicity at least two there. Thus \(2R\sim2R'\) implies \(R=R'\).

When \(Z=1\) and \(xy\ne0\), set \(r=x^2y\). Using \(x^7=1\) gives \(r^3+r+1=0\). The cubic is irreducible over \(\mathbb F_2\), so it has three distinct roots in \(K\), each corresponding to seven points. Including the three points on the coordinate axes, the divisor \(E=\sum_{Q\in C(K)} Q\) has degree 24. The sextic

\[
S=YZ^5+XY^5+X^2Y^2Z^2+X^5Z
\]

vanishes at all 24 points. Indeed, on the affine part just considered, \(S=x^{-2}(r+r^5+r^2+1)=0\) since \(r^5=r^2+r+1\). In the lexicographic order \(X>Y>Z\), its leading monomial \(X^5Z\) is not divisible by the leading monomial \(X^3Y\) of the curve equation, so \(S\) does not contain the curve as a component. By B\'{e}zout's theorem, the section cut out by \(S\) on the curve is exactly \(E\).

Take \(P=([3],[51],1)\), with conjugate point \(\bar P=([13],[43],1)\). At \(P\), \(F_y=[54]\ne0\), where \(F=x^3y+y^3+x\). Choose the local parameter \(u=x-[3]\). Substitution of the following expression into \(F\) verifies that all terms through degree seven vanish:

\[
y\equiv [51]+[25]u+[57]u^2+[18]u^3+[14]u^4+u^5+[40]u^6+[43]u^7
\pmod {u^8}.
\]

Substitute this expression into the equations of the following line and conic:

\[
\begin{aligned}
l&=X+[15]Y+[14]Z,\\
B&=X^2+[54]XY+[62]Y^2+[14]XZ+[17]YZ+[18]Z^2 .
\end{aligned}
\]

The constant and linear terms of \(l\) vanish, as do all terms of degrees zero through seven of \(B\). Since \(l\) is defined over \(K\), it also has a zero of multiplicity at least two at \(\bar P\). Another application of B\'{e}zout's theorem gives the sections

\[
H=(l)_0=2P+2\bar P,\qquad (B)_0=8P .
\]

Thus \(H\sim K_C\) and \(E\sim6H\). Let \(A=[P-\bar P]\in\operatorname{Pic}^0(C_L)\); then \(4A=[8P-2H]=0\). By~\eqref{eq:klein2} and \(P\ne\bar P\), we have \(2A\ne0\), so \(A\) has order exactly four.

Take

\[
D=5H-6P=4P+10\bar P.
\]

Its support is disjoint from \(E\), \(\deg D=14\), \(\ell(D)=12\), and \(D+\bar D=7H\sim E+K_C\). Evaluate \(\mathcal L(D)\) at the 24 points of \(E\). Since \(\deg D<24\), evaluation is injective.

If a nonzero function vanishes at thirteen of these points, let \(T\) denote their sum. Then \((f)+D-T=R\) is an effective divisor of degree one, that is, an \(L\)-rational point. Subtracting conjugates and using \(\bar T=T\) gives

\[
[R-\bar R]=[D-\bar D]=-6A .
\]

The right-hand side has order exactly two, so \(2R\sim2\bar R\). By~\eqref{eq:klein2}, this implies \(R=\bar R\), contradicting the nonzero right-hand side. Thus a nonzero codeword has at most twelve zero positions, and the minimum distance is at least 12.

Hence Lemma~\ref{lem:curve} gives a Hermitian self-dual code $[24,12,\delta]_{64}$ with $\delta\ge12$, and consequently $r_{23}(8)\le8$.

For the other five parameter pairs, Appendix~\ref{app:curve} supplies smooth plane quartics and evaluation divisors satisfying~\eqref{eq:div}. Lemma~\ref{lem:curve} gives the corresponding rank bounds.

\Needspace{6\baselineskip}\medskip\noindent\textbf{Case 2.} The 44 parameter pairs obtained from curves in odd characteristic.\par\nobreak

Write $K=\F_s$ and $F=\F_{s^2}$, and let $\sigma$ be the $s$-power Frobenius map. We use exact finite-field arithmetic. The tables specify the curves and the pushforwards of divisor classes. The exclusion steps can be reproduced using the verification programs in Appendix~\ref{app:inputs}.
For $s$ in Table~\ref{tab:oddcurves}, take $X$ to be the smooth projective model of
\[
 y^2=f(x),\qquad z^2=g_0(x)
\]
Let $E_1,E_2,Y$ be the three quotient curves $y^2=f(x)$, $z^2=g_0(x)$, and $w^2=fg_0$, respectively, with quotient maps $\pi_i$ of degree two. A triple $(a,b,c)$ in the table denotes $x^3+ax^2+bx+c$. For $s=25$ the base field is $\F_5[b]/(b^2-2)$, and for $s=27$ it is $\F_3[b]/(b^3-b-1)$; small integers encode the coefficients in the basis $1,b,b^2$ by their base-characteristic digits in increasing order. The other rows use prime fields. The two cubics in each row are distinct and have no root over the base field, so they remain irreducible over its quadratic extension. The ramification index above the six finite branch values and infinity is two. Both points above infinity are rational over the base field; choose either as the base point $O$. Riemann--Hurwitz gives $g=4$. The curve for $s=17$ appears in Howe~\cite{Howe}.

\begin{table}[H]
\centering\small\setlength{\tabcolsep}{5pt}
\caption{Parameters, fixed polynomials, and point counts for curves in odd characteristic}\label{tab:oddcurves}
\begin{tabular}{rlrrrrr}
\toprule $s$&$N$&$f$&$g_0$&$\#X(\F_s)$&$\#X(F)$&$\#X(\F_{s^4})$\\\midrule
11&29&$(0,-1,4)$&$(6,0,9)$&30&126&15414\\
13&33,35,37&$(0,0,9)$&$(12,9,3)$&38&126&28854\\
17&37,39,41,43,45&$(0,1,8)$&$(-5,-2,-8)$&46&230&84934\\
19&41,43,45&$(0,-1,11)$&$(15,-1,9)$&46&334&131510\\
23&49,51,53&$(0,-1,4)$&$(-3,9,3)$&54&478&281174\\
25&53,55,57,59,61&$(23,15,11)$&$(24,24,20)$&62&502&391782\\
27&57&$(24,26,8)$&$(26,10,17)$&58&710&534214\\
29&61,63,65&$(0,-2,24)$&$(-3,-5,8)$&66&750&711894\\
31&65,67,69&$(0,-3,6)$&$(-4,-5,22)$&70&846&926646\\
37&77&$(0,-1,21)$&$(30,3,7)$&78&1254&1877862\\
43&89&$(0,-1,10)$&$(16,28,15)$&90&1662&3423030\\
\bottomrule
\end{tabular}
\end{table}

Write $J=\operatorname{Jac}(X)$. Let $\Phi$ be the homomorphism consisting of the pushforwards on Jacobians induced by the three quotient maps, and $\Psi$ the sum of their pullbacks. The pushforward composed with the corresponding pullback is multiplication by two, $[2]$. A composition involving different quotients is fixed by the hyperelliptic involution of the target quotient, which acts as negation on degree-zero classes; hence the cross terms are killed by two. Since an abelian variety is connected and reduced, a group homomorphism from it to a finite group scheme is zero. Thus $\Phi\Psi=[2]$. Both sides have dimension four, so $\Psi$ is an isogeny. From $\Phi\Psi=[2]$ and the surjectivity of $\Psi$, we get $\Psi\Phi=[2]$. The elliptic quotients have no nonzero points of order two over $F$. The nonzero geometric two-torsion classes of $Y$ correspond to unordered pairs of its six branch points; the Frobenius over $F$ has two orbits of size three on these points and fixes no pair. Thus each quotient Jacobian has a group of $F$-rational points of odd order. The isogeny is defined over the base field, and the induced isomorphism of rational $\ell$-adic Tate modules (for a prime $\ell\ne\operatorname{char} F$) commutes with Frobenius. Since the number of rational points equals the value of the characteristic polynomial of Frobenius at $1$ (see~\cite{Milne}), isogenous Jacobians have the same point counts over $F$. Consequently $J(F)$ also has odd order, and $\Phi$ is an isomorphism on $F$-rational points.

\begin{table}[H]
\centering\small
\caption{Chosen divisor classes and exact counts of candidates excluded}\label{tab:odddiffs}
\begin{tabular}{rrrrrr}
\toprule $s$&$i^2$&$L_1$&$L_2$&$Q$&Candidates\\\midrule
11&2&$(2,44)$&$(7,22)$&$(12,21)$&262\\
13&2&$(10,26)$&$(5,39)$&$(36,55)$&414\\
17&3&$(14,34)$&$(2,238)$&$(37,162)$&508\\
19&2&$(8,19)$&$(2,57)$&$(31,157)$&744\\
23&5&$(18,460)$&$(1,414)$&$(43,26)$&977\\
25&$b$&$(6,150)$&$(21,150)$&$(125,39)$&1055\\
27&2&$(13,270)$&$(3,81)$&$(29,157)$&1212\\
29&2&$(12,580)$&$(26,348)$&$(264,255)$&1454\\
31&3&$(8,589)$&$(3,589)$&$(91,885)$&1820\\
37&2&$(3,74)$&$(31,37)$&$(38,546)$&2378\\
43&2&$(3,817)$&$(16,301)$&$(43,210)$&3180\\
\bottomrule
\end{tabular}
\end{table}

In $F$, the integer $u+sv$ encodes $u+vi$; see Table~\ref{tab:odddiffs} for $i^2$. Take the quartic extension $F[t]$ with $t^2=i$ for $s=13,17,25,29,37$ and $t^2=1+i$ otherwise. All the right-hand sides are nonsquares. In the table, $L_i\in E_i(F)$ satisfy $\sigma L_i=-L_i$, and $Q\in Y(F)$. Set
\[
 \delta=\Phi^{-1}(L_1,L_2,[Q-\sigma Q]).
\]
It follows that $\sigma\delta=-\delta$. The explicit computations below show that $[R-\sigma R]\ne\delta$ for every effective divisor $R$ of degree two defined over $F$.

Every such $R$ is either the sum of two $F$-rational points (possibly equal) or the sum of a point over $\F_{s^4}$ that is not rational over $F$ and its $\sigma^2$-conjugate. With $n=\#X(F)$ and $m=\#X(\F_{s^4})$, their total number is $n(n+1)/2+(m-n)/2$. First, the group laws on the elliptic quotients retain only divisors whose two pushforward differences equal $L_1,L_2$. The resulting counts appear in the final column of Table~\ref{tab:odddiffs}.

If the two images of $R$ on $Y$ are $A,B$, equality in the third projection requires
\[
 A+B+\iota\sigma A+\iota\sigma B+\iota Q+\sigma Q\sim3H,
\]
where $\iota$ is the hyperelliptic involution and $H$ is the fiber at infinity. After removing full two-point fibers, retain the candidate if no points remain ($r=0$). If the remaining degree is positive and $2r\le4$, then $\mathcal L(rH)$ consists only of polynomials in $x$ of degree at most $r$, which cannot vanish on the remaining divisor with the required multiplicities. For $r=3$, a basis is $1,x,x^2,x^3,w$. Check the five-column evaluation matrix for full column rank, supplementing evaluations at repeated points by derivatives according to their multiplicities, or using ordinary evaluations alone as a necessary vanishing condition. At a double unramified point the derivative of $w$ is $(f'g_0+fg_0')/(2w)$. Equivalently, the verification program checks whether $w$ satisfies cubic interpolation at the six nodes counted with multiplicity, or performs finite-field elimination directly. Every candidate that cannot be excluded is retained. In every row of the table, all candidates are excluded. The computation uses only the fixed data in the tables and the finite-field operations just described, without random search.

Let $S$ be the sum of $2h=N+1$ distinct base-field points. By Table~\ref{tab:oddcurves}, each pair $(N,s)$ listed in this case satisfies $\#X(\F_s)\ge N+1$. Since $J(F)$ has odd order, we can take
\[
 [D]=(h+3)[O]+
 \tfrac12\big([S+K_X-(2h+6)O]+\delta\big).
\]
Division by two in a group of odd order is uniquely defined. Since $S,K_X,O$ are defined over the base field and $\sigma\delta=-\delta$, the displayed class satisfies $D+\sigma D\sim S+K_X$ and $[D-\sigma D]=\delta$. A rational divisor class over a finite field is represented by a divisor over that field. Lemma~\ref{lem:curve} therefore gives the rank bounds.

For the remaining 15 pairs, the curves in odd characteristic, the evaluation divisors and the verification of both conditions in~\eqref{eq:div} are given in Appendix~\ref{app:newodd}. Lemma~\ref{lem:curve} yields the rank bounds.

\Needspace{6\baselineskip}\medskip\noindent\textbf{Case 3.} $(N,s)\in\{(35,16),(37,16),(39,16),(67,32),(69,32),(41,16),(43,16)\}$.\par\nobreak

Let $X$ be the smooth projective model of $y^2+y=f(x),\ z^2+z=g_0(x)$, and write $J=\operatorname{Jac}(X)$. With $\Phi,\Psi$ defined as above, we still have $\Phi\Psi=[2]$, but we do not rely on the injectivity of $\Phi$. Set $G_i=\ker(1+\sigma)$, where the kernel is taken on the group of $F$-rational points of each quotient Jacobian. For any solution of the divisor-class equation $D_0+\sigma D_0\sim S+K_X$, set $D=D_0+\Psi(U)$ with $U\in\prod_iG_i$. Then
\[
 \Phi(D-\sigma D)=\Phi(D_0-\sigma D_0)+4U.
\]
The divisor-class equation above is solvable: $(\sigma-1)(\sigma+1)=\sigma^2-1$ has finite kernel $J(F)$, so $\sigma^2-1$ is an isogeny, and $1+\sigma$ is also an isogeny and is surjective on geometric points. If $(1+\sigma)z=b$ and $\sigma b=b$, then $(\sigma^2-1)z=0$, so $z$ is defined over $F$. Choosing a base-field rational point as a base point reduces the equation to degree-zero divisor classes; rational classes are represented by divisors over the corresponding finite field.

We first prove the bounds for $(N,s)=(35,16),(37,16)$.
Use the base field $\F_2[b]/(b^4+b+1)$ and extension $F=\F_{16}[t]/(t^2+t+8)$. Integers encode binary coefficients in increasing order of degree; $u+16v$ denotes $u+vt$. Take $f=x+6/x$ and $g_0=x+6/(x+1)$. Each of the three branch values has two base-field points above it, each with different exponent two (the coefficient in the different divisor; see~\cite{Stichtenoth,WS}), so the genus is three. The numbers of points over the base field and its quadratic extension are 38 and 206, respectively. All three elliptic quotients can be written as $V^2+uV=u^3+Bu$. For the first two, $B=6$ with $u=x,x+1$, respectively; for the third, $B=6^2$ with $u=6/x+6$. The second coordinates are $uy,u(z+C),u(y+z)$, where $C$ is the least integer-encoded solution of $C^2+C=1$. Each quotient has 24 base-field rational points, so $|G_i|=10$, and $2G_i=8G_i$ is a group of order five. Since $\Phi(D_0-\sigma D_0)\in\prod_i G_i$ and $8G_i=2G_i$, as $U$ varies, $2\Phi(D-\sigma D)$ ranges over exactly $\prod_i2G_i$. The program \texttt{check16.py} enumerates all 206 points and obtains 89 distinct doubled triples of projected differences; none equals $((15,243),(15,243),O_E)$. The program also verifies that the components of this triple belong to the corresponding $2G_i$. Here $g-2=1$, so this target satisfies the general evaluation criterion. Choosing 36 or 38 base-field points gives the two rank bounds.

For the three genus-four pairs $(39,16),(67,32),(69,32)$, the explicit divisors and verification of both conditions in~\eqref{eq:div} are given in Appendix~\ref{app:morecurves}. Lemma~\ref{lem:curve} yields the corresponding rank bounds.

In addition, the genus-four curves for $(41,16),(43,16)$ and the verification of both conditions in~\eqref{eq:div} are provided in Appendix~\ref{app:newbinary}.

\end{proof}
 
\section{Graph states, stabilizer codes, and verification}\label{app:graph}
\subsection{Graph constructions over finite fields}
\begin{applemma}\label{lem:graph_more}
We have $r_{21}(7)\le7$, $r_{21}(8)\le8$, $r_{21}(9)\le9$, $r_{23}(9)\le9$, and $r_{19}(3)\le81$.
\end{applemma}
\begin{proof}

Let $C(c)_{ij}=c_{(j-i)\bmod m}$ be a circulant matrix. For local dimension seven, take $m=10$,
\[
\begin{gathered}
 \begin{aligned}c&=(0,4,3,5,6,4,6,5,3,4),\quad d=(4,5,3,0,5,6,3,2,1,0),\\ e&=(0,3,4,2,1,3,1,2,4,3),\end{aligned}\\
 M=\begin{pmatrix}C(c)&C(d)&0\\C(d)^t&C(e)&2\mathbf1\\0&2\mathbf1^t&0\end{pmatrix},
 \quad L=(5\mathbf1_{10}^t,\mathbf0_{10}^t,1).
\end{gathered}
\]
For all $\binom{21}{10}=352716$ subsets $T$, the stacked matrix in~\eqref{eq:aug} has full rank after adding the label (without it, ranks nine and ten occur 5940 and 346776 times, respectively). Hence $r_{21}(7)\le7$.

The matrices of the other three graphs on $n=2m$ vertices are
\[
 B=\begin{pmatrix}C(c)&C(d)\\C(d)^t&C(e)\end{pmatrix},
\]
The graph orders, field sizes and subset counts are listed below; the circulant first rows follow the table. The field $\F_8$ uses binary encoding with $t^3+t+1=0$; for $\F_9$ take $i^2=-1$, with $a+3b$ encoding $a+bi$.
\begin{center}\small\begin{tabular}{rrrr}\toprule
$n$&$s$&$k$&Number of subsets\\\midrule
22&8&10&646646\\
22&9&10&646646\\
24&9&11&2496144\\
\bottomrule\end{tabular}\end{center}
\[\begin{aligned}(n,s)&=(22,8),\\c&=(0,5,7,2,1,3,3,1,2,7,5),\\d&=(1,0,6,5,7,0,0,7,5,6,0),\\e&=(0,5,7,2,1,3,3,1,2,7,5).\end{aligned}\]
\[\begin{aligned}(n,s)&=(22,9),\\c&=(0,0,7,5,3,1,1,3,5,7,0),\\d&=(2,3,6,0,2,3,3,2,0,6,3),\\e&=(0,0,5,7,6,2,2,6,7,5,0).\end{aligned}\]
\[\begin{aligned}(n,s)&=(24,9),\\c&=(0,5,5,5,4,8,6,8,4,5,5,5),\\d&=(3,4,6,7,7,6,8,6,7,7,6,4),\\e&=(0,3,3,3,1,2,4,2,1,3,3,3).\end{aligned}\]

The adjacency submatrix associated with every $k$-element subset in each graph has full column rank. Tracing out the last party gives uniform mixed states of ranks eight, nine, and nine, respectively.

\paragraph{Nineteen parties of local dimension three.}
The nineteen-party ternary system uses two circulant blocks of order nine over $\F_3$ and a final party. Take
\[
 \begin{aligned}c&=(0,2,1,2,2,2,2,1,2),\quad d=(1,2,0,0,0,2,0,0,2),\\e&=(0,0,1,1,0,0,1,1,0).\end{aligned}
\]
The block matrix of the first eighteen parties is as above. Every edge from the final party to the first block has weight two, and every edge to the second block has weight zero. The four label rows are

{\small\setlength{\arraycolsep}{2.5pt}\renewcommand{\arraystretch}{1.08}
\[
L=\left[\begin{array}{@{}*{19}{r}@{}}
1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
0 & 1 & 2 & 0 & 1 & 2 & 0 & 1 & 2 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1\\
0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 0\\
0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 2 & 0 & 1 & 2 & 0 & 1 & 2 & 0
\end{array}\right]
\]
}

They are linearly independent, and all $\binom{19}{9}=92378$ subsets satisfy~\eqref{eq:aug}, so $r_{19}(3)\le81$.

\end{proof}

\paragraph{Fixed fifteen-party graph matrices and labels.}\label{app:15data}
Lemma~\ref{lem:15_graphs} uses the following $M_s$ and $L_s$. The subscript $(5,10)$ denotes the graph over the five-element field used specifically in the dimension-ten construction of Lemma~\ref{lem:15_ranks}. Rows and columns are indexed by $0,\ldots,14$, without further permutations. The four-element and eight-element fields use binary coefficients with $t^2+t+1=0$ and $t^3+t+1=0$, respectively. The $L$ below each matrix is its single-row label.
\Needspace{19\baselineskip}
\noindent
\begin{minipage}[t]{0.49\linewidth}\centering\small\setlength{\arraycolsep}{2.4pt}\renewcommand{\arraystretch}{1.04}
\[M_{3}=\begin{bmatrix}0&0&1&1&0&0&1&2&2&1&0&1&0&0&1\\0&0&0&1&1&1&0&1&2&2&1&0&1&0&0\\1&0&0&0&1&2&1&0&1&2&0&1&0&1&0\\1&1&0&0&0&2&2&1&0&1&0&0&1&0&1\\0&1&1&0&0&1&2&2&1&0&1&0&0&1&0\\0&1&2&2&1&0&2&0&0&2&2&2&0&0&2\\1&0&1&2&2&2&0&2&0&0&2&2&2&0&0\\2&1&0&1&2&0&2&0&2&0&0&2&2&2&0\\2&2&1&0&1&0&0&2&0&2&0&0&2&2&2\\1&2&2&1&0&2&0&0&2&0&2&0&0&2&2\\0&1&0&0&1&2&2&0&0&2&0&1&0&0&1\\1&0&1&0&0&2&2&2&0&0&1&0&1&0&0\\0&1&0&1&0&0&2&2&2&0&0&1&0&1&0\\0&0&1&0&1&0&0&2&2&2&0&0&1&0&1\\1&0&0&1&0&2&0&0&2&2&1&0&0&1&0\end{bmatrix}\]
\[L_{3}=(0,0,0,0,0,1,1,1,1,1,0,0,0,0,0)\]
\end{minipage}\hfill
\begin{minipage}[t]{0.49\linewidth}\centering\small\setlength{\arraycolsep}{2.4pt}\renewcommand{\arraystretch}{1.04}
\[M_{4}=\begin{bmatrix}0&2&0&3&0&0&2&2&0&0&2&3&0&0&0\\2&0&0&1&1&3&2&0&1&3&3&1&0&3&1\\0&0&0&2&0&2&0&0&2&1&3&2&3&2&3\\3&1&2&0&1&2&0&2&3&2&3&3&1&2&3\\0&1&0&1&0&0&0&0&1&0&1&1&0&1&1\\0&3&2&2&0&0&0&2&2&0&0&0&0&0&3\\2&2&0&0&0&0&0&0&0&2&3&0&0&2&3\\2&0&0&2&0&2&0&0&3&0&2&0&0&3&0\\0&1&2&3&1&2&0&3&0&3&1&1&0&1&3\\0&3&1&2&0&0&2&0&3&0&0&3&3&0&1\\2&3&3&3&1&0&3&2&1&0&0&1&0&1&1\\3&1&2&3&1&0&0&0&1&3&1&0&3&1&2\\0&0&3&1&0&0&0&0&0&3&0&3&0&1&3\\0&3&2&2&1&0&2&3&1&0&1&1&1&0&3\\0&1&3&3&1&3&3&0&3&1&1&2&3&3&0\end{bmatrix}\]
\[L_{4}=(2,0,3,2,0,2,2,2,0,3,0,1,3,2,1)\]
\end{minipage}
\par\medskip
\Needspace{19\baselineskip}
\noindent
\begin{minipage}[t]{0.49\linewidth}\centering\small\setlength{\arraycolsep}{2.4pt}\renewcommand{\arraystretch}{1.04}
\[M_{5}=\begin{bmatrix}0&0&1&4&3&3&4&0&1&3&2&2&3&1&0\\0&0&0&4&1&0&3&3&1&2&2&3&4&1&3\\1&0&0&3&1&3&2&1&2&2&2&1&1&0&0\\4&4&3&0&0&3&0&3&3&1&2&1&0&2&1\\3&1&1&0&0&1&1&2&0&2&2&0&3&2&1\\3&0&3&3&1&0&0&4&1&3&2&1&4&0&2\\4&3&2&0&1&0&0&4&0&1&2&1&3&3&3\\0&3&1&3&2&4&4&0&3&0&2&3&0&1&1\\1&1&2&3&0&1&0&3&0&1&2&2&2&0&1\\3&2&2&1&2&3&1&0&1&0&2&0&1&1&0\\2&2&2&2&2&2&2&2&2&2&0&2&2&2&2\\2&3&1&1&0&1&1&3&2&0&2&0&0&1&2\\3&4&1&0&3&4&3&0&2&1&2&0&0&3&1\\1&1&0&2&2&0&3&1&0&1&2&1&3&0&2\\0&3&0&1&1&2&3&1&1&0&2&2&1&2&0\end{bmatrix}\]
\[L_{5}=(4,4,1,4,1,4,4,4,1,1,2,1,4,1,1)\]
\end{minipage}\hfill
\begin{minipage}[t]{0.49\linewidth}\centering\small\setlength{\arraycolsep}{2.4pt}\renewcommand{\arraystretch}{1.04}
\[M_{7}=\begin{bmatrix}0&2&2&2&0&4&4&3&0&5&2&0&2&1&3\\2&0&2&6&1&3&2&2&1&6&3&2&5&4&1\\2&2&0&1&4&1&5&2&4&3&3&6&4&2&3\\2&6&1&0&2&1&2&3&3&2&0&6&4&5&6\\0&1&4&2&0&0&6&5&5&2&3&4&1&1&0\\4&3&1&1&0&0&2&4&1&6&6&3&2&1&4\\4&2&5&2&6&2&0&0&3&6&4&0&4&1&2\\3&2&2&3&5&4&0&0&5&2&6&6&4&1&0\\0&1&4&3&5&1&3&5&0&3&1&3&0&1&6\\5&6&3&2&2&6&6&2&3&0&0&4&3&6&6\\2&3&3&0&3&6&4&6&1&0&0&3&4&4&2\\0&2&6&6&4&3&0&6&3&4&3&0&0&2&2\\2&5&4&4&1&2&4&4&0&3&4&0&0&3&1\\1&4&2&5&1&1&1&1&1&6&4&2&3&0&5\\3&1&3&6&0&4&2&0&6&6&2&2&1&5&0\end{bmatrix}\]
\[L_{7}=(4,3,0,0,1,0,4,2,1,0,3,5,1,5,3)\]
\end{minipage}
\par\medskip
\Needspace{19\baselineskip}
\noindent
\begin{minipage}[t]{0.49\linewidth}\centering\small\setlength{\arraycolsep}{2.4pt}\renewcommand{\arraystretch}{1.04}
\[M_{8}=\begin{bmatrix}0&6&2&7&0&5&2&6&4&3&4&7&0&2&1\\6&0&2&3&3&5&3&4&3&1&2&7&0&3&5\\2&2&0&1&3&2&2&5&1&1&6&1&3&2&0\\7&3&1&0&4&5&5&2&0&3&5&7&0&1&3\\0&3&3&4&0&3&3&1&4&0&0&1&5&1&3\\5&5&2&5&3&0&4&2&2&3&3&1&1&2&4\\2&3&2&5&3&4&0&3&5&3&4&5&4&1&7\\6&4&5&2&1&2&3&0&3&2&5&3&2&4&4\\4&3&1&0&4&2&5&3&0&3&4&7&6&6&3\\3&1&1&3&0&3&3&2&3&0&7&2&4&3&5\\4&2&6&5&0&3&4&5&4&7&0&6&0&0&3\\7&7&1&7&1&1&5&3&7&2&6&0&6&0&7\\0&0&3&0&5&1&4&2&6&4&0&6&0&3&7\\2&3&2&1&1&2&1&4&6&3&0&0&3&0&0\\1&5&0&3&3&4&7&4&3&5&3&7&7&0&0\end{bmatrix}\]
\[L_{8}=(4,0,7,2,6,0,4,7,1,4,5,2,3,6,4)\]
\end{minipage}\hfill
\begin{minipage}[t]{0.49\linewidth}\centering\small\setlength{\arraycolsep}{2.4pt}\renewcommand{\arraystretch}{1.04}
\[M_{5,10}=\begin{bmatrix}0&1&2&1&2&4&4&0&3&3&2&3&0&4&1\\1&0&4&3&4&0&2&3&0&4&2&1&1&3&3\\2&4&0&1&4&3&1&0&3&2&0&0&2&2&1\\1&3&1&0&1&1&3&2&2&1&1&0&3&1&0\\2&4&4&1&0&3&1&1&3&1&0&1&4&0&0\\4&0&3&1&3&0&2&2&1&0&3&0&2&1&2\\4&2&1&3&1&2&0&0&3&0&2&3&4&4&0\\0&3&0&2&1&2&0&0&0&4&1&1&1&2&3\\3&0&3&2&3&1&3&0&0&3&0&4&3&0&1\\3&4&2&1&1&0&0&4&3&0&4&2&0&3&4\\2&2&0&1&0&3&2&1&0&4&0&0&3&3&0\\3&1&0&0&1&0&3&1&4&2&0&0&2&4&0\\0&1&2&3&4&2&4&1&3&0&3&2&0&0&4\\4&3&2&1&0&1&4&2&0&3&3&4&0&0&2\\1&3&1&0&0&2&0&3&1&4&0&0&4&2&0\end{bmatrix}\]
\[L_{5,10}=(2,1,4,1,2,1,2,1,3,3,3,1,0,0,1)\]
\end{minipage}
\par\medskip

\paragraph{Eight-dimensional graph matrix for the fifteen-party construction in dimension 24}
In $\F_8=\F_2[t]/(t^3+t+1)$, the integers $0,\ldots,7$ encode linear combinations of $1,t,t^2$ by their binary coefficients. For a five-tuple $w$, let $C(w)$ be the circulant matrix with first row $w$, that is, $C(w)_{ij}=w_{(j-i)\bmod 5}$, with zero-based indices. The dimension-24 construction in Theorem~\ref{thm:15} uses $M_3,L_3$ above and the following graph matrix of order fifteen:
\[
 \widetilde M_8=
 \begin{bmatrix}
 C(\mathtt{03223})&C(\mathtt{56546})&C(\mathtt{36742})\\
 C(\mathtt{56456})&C(\mathtt{03223})&C(\mathtt{24763})\\
 C(\mathtt{32476})&C(\mathtt{23674})&C(\mathtt{00000})
 \end{bmatrix},
 \qquad
 \widetilde L_8=(6,6,6,6,6\mid 2,2,2,2,2\mid 1,1,1,1,1).
\]
Its symmetry, zero diagonal, and all 6435 rank conditions used in the proof of the theorem are checked by the accompanying programs.

\subsection{Additive codes and Hermitian self-dual codes}\label{app:other_ranks}
\begin{applemma}\label{lem:codes_more}
We have $r_{19}(2)\le64$, $r_{21}(4)\le64$, $r_{23}(7)\le7$, and $r_{27}(9)\le9$.
\end{applemma}
\begin{proof}
For nineteen parties of local dimension two, take $\F_4=\F_2[t]/(t^2+t+1)$, using digits $0,1,2,3$ to encode binary coefficients. The following thirteen rows generate an $\F_2$-linear additive code over $\F_4$:

{\small\setlength{\arraycolsep}{2.5pt}\renewcommand{\arraystretch}{1.08}
\[
G=\left[\begin{array}{@{}*{19}{r}@{}}
0 & 0 & 2 & 3 & 3 & 0 & 1 & 0 & 1 & 1 & 0 & 2 & 2 & 3 & 1 & 3 & 1 & 1 & 1\\
3 & 2 & 3 & 1 & 0 & 2 & 1 & 1 & 3 & 0 & 0 & 3 & 3 & 3 & 0 & 2 & 0 & 0 & 0\\
2 & 1 & 0 & 2 & 0 & 0 & 0 & 0 & 1 & 3 & 2 & 3 & 1 & 1 & 0 & 0 & 2 & 2 & 2\\
2 & 3 & 0 & 0 & 2 & 1 & 0 & 2 & 1 & 3 & 1 & 3 & 3 & 1 & 1 & 2 & 3 & 3 & 1\\
0 & 2 & 3 & 1 & 1 & 0 & 1 & 1 & 0 & 2 & 3 & 0 & 1 & 3 & 0 & 3 & 2 & 3 & 2\\
1 & 1 & 3 & 3 & 2 & 0 & 3 & 0 & 2 & 2 & 2 & 3 & 2 & 2 & 1 & 1 & 0 & 0 & 0\\
3 & 1 & 3 & 0 & 2 & 1 & 2 & 3 & 0 & 1 & 1 & 1 & 1 & 0 & 3 & 2 & 2 & 2 & 2\\
3 & 1 & 2 & 0 & 1 & 2 & 1 & 3 & 1 & 0 & 0 & 1 & 0 & 0 & 1 & 1 & 2 & 0 & 0\\
0 & 2 & 0 & 2 & 0 & 3 & 2 & 2 & 0 & 0 & 3 & 1 & 0 & 3 & 1 & 1 & 0 & 0 & 0\\
1 & 1 & 3 & 2 & 1 & 0 & 1 & 3 & 2 & 3 & 0 & 1 & 0 & 0 & 1 & 2 & 0 & 1 & 2\\
1 & 1 & 1 & 2 & 3 & 2 & 3 & 2 & 0 & 1 & 3 & 0 & 2 & 1 & 3 & 2 & 1 & 1 & 0\\
3 & 2 & 2 & 2 & 1 & 0 & 1 & 1 & 1 & 0 & 1 & 1 & 3 & 2 & 2 & 3 & 0 & 2 & 2\\
3 & 3 & 2 & 0 & 0 & 3 & 1 & 2 & 3 & 2 & 1 & 2 & 3 & 1 & 1 & 2 & 2 & 0 & 1
\end{array}\right]
\]
}

Its trace-Hermitian Gram matrix is zero (the inner product is $\operatorname{Tr}_{\F_4/\F_2}(\sum_i u_i\bar v_i)$). Enumerating all $2^{13}$ binary row combinations, including zero, gives the weight enumerator
\[
 1+398z^{10}+1540z^{12}+3324z^{14}+2491z^{16}+438z^{18}.
\]
The constant term one ensures independence, and the nonzero weights are at least ten. Lemma~\ref{lem:stab} gives $r_{19}(2)\le2^6=64$.

For twenty-one parties of local dimension four, take $\F_{16}=\F_2[t]/(t^4+t+1)$, encoding polynomial coefficients in increasing order by a single hexadecimal digit. The nine rows of the generator matrix are

{\small\setlength{\arraycolsep}{2.5pt}\renewcommand{\arraystretch}{1.08}
\[
G=\left[\begin{array}{@{}*{21}{r}@{}}
1 & 8 & c & a & f & 0 & 0 & 0 & 0 & 0 & d & 2 & 3 & b & 7 & 9 & 4 & 6 & 5 & e & 0\\
0 & 0 & 0 & 0 & 0 & 1 & 8 & c & a & f & 9 & 4 & 6 & 5 & e & 7 & d & 2 & 3 & b & 0\\
1 & c & f & 8 & a & 0 & 0 & 0 & 0 & 0 & 9 & 6 & e & 4 & 5 & b & d & 3 & 7 & 2 & 0\\
0 & 0 & 0 & 0 & 0 & 1 & c & f & 8 & a & 3 & 7 & 2 & b & d & 4 & 5 & 9 & 6 & e & 0\\
1 & a & 8 & f & c & 0 & 0 & 0 & 0 & 0 & 2 & 7 & 3 & d & b & 5 & 4 & e & 6 & 9 & 0\\
0 & 0 & 0 & 0 & 0 & 1 & a & 8 & f & c & 5 & 4 & e & 6 & 9 & 7 & 3 & d & b & 2 & 0\\
1 & f & a & c & 8 & 0 & 0 & 0 & 0 & 0 & 5 & 6 & 4 & 9 & e & 3 & 2 & d & 7 & b & 0\\
0 & 0 & 0 & 0 & 0 & 1 & f & a & c & 8 & b & 3 & 2 & d & 7 & 5 & 6 & 4 & 9 & e & 0\\
d & d & d & d & d & 1 & 1 & 1 & 1 & 1 & b & b & b & b & b & 5 & 5 & 5 & 5 & 5 & d
\end{array}\right]
\]
}

Exact verification gives $G\bar G^t=0$, and all 352716 eleven-column restrictions have rank nine. If a nonzero codeword had weight at most ten, eleven columns chosen among its zero positions would have a nonzero vector in the left null space, a contradiction. Lemma~\ref{lem:stab} gives $r_{21}(4)\le4^{21-18}=64$.

\paragraph{Twenty-three parties of local dimension seven and twenty-seven parties of local dimension nine.}\label{app:newcodes}
Over $\F_{49}=\F_7[i]$ with $i^2=-1$, and $\F_{81}=\F_3[i,t]$ with $i^2=-1,t^2=1+i$, respectively, take $G=[I_h\mid B]$ with $h=12,14$. The fixed matrices $B_{12},B_{14}$ are as follows. Encode $a+bi$ and $a+bi+ct+dit$ using $a+7b$ and $a+3b+9c+27d$, respectively.
{\small\setlength{\arraycolsep}{2.5pt}\renewcommand{\arraystretch}{1.08}
\[
B_{12}=\left[\begin{array}{@{}*{12}{r}@{}}
46 & 2 & 28 & 28 & 24 & 15 & 1 & 7 & 30 & 3 & 40 & 46\\
31 & 30 & 40 & 35 & 23 & 5 & 12 & 22 & 13 & 46 & 8 & 40\\
6 & 35 & 12 & 6 & 9 & 37 & 26 & 19 & 19 & 12 & 27 & 7\\
37 & 40 & 28 & 21 & 2 & 10 & 5 & 27 & 18 & 15 & 40 & 21\\
3 & 41 & 15 & 17 & 39 & 3 & 44 & 14 & 20 & 7 & 36 & 4\\
4 & 45 & 31 & 37 & 29 & 8 & 36 & 18 & 34 & 7 & 10 & 7\\
11 & 28 & 43 & 44 & 2 & 45 & 41 & 13 & 7 & 28 & 39 & 18\\
13 & 12 & 48 & 28 & 25 & 32 & 9 & 34 & 12 & 3 & 7 & 38\\
11 & 3 & 39 & 29 & 19 & 19 & 11 & 12 & 5 & 17 & 10 & 24\\
27 & 6 & 12 & 43 & 39 & 4 & 46 & 1 & 1 & 47 & 46 & 3\\
12 & 14 & 37 & 6 & 10 & 24 & 43 & 14 & 30 & 47 & 32 & 4\\
9 & 14 & 33 & 15 & 48 & 45 & 2 & 7 & 40 & 35 & 4 & 14
\end{array}\right]
\]
}

{\small\setlength{\arraycolsep}{2.5pt}\renewcommand{\arraystretch}{1.08}
\[
B_{14}=\left[\begin{array}{@{}*{14}{r}@{}}
67 & 27 & 44 & 1 & 24 & 18 & 25 & 14 & 31 & 65 & 69 & 29 & 29 & 50\\
27 & 49 & 70 & 16 & 77 & 32 & 3 & 3 & 64 & 58 & 56 & 66 & 1 & 17\\
57 & 26 & 30 & 38 & 49 & 69 & 72 & 14 & 55 & 45 & 38 & 66 & 23 & 13\\
26 & 74 & 60 & 38 & 51 & 53 & 16 & 36 & 24 & 36 & 4 & 7 & 55 & 80\\
79 & 57 & 20 & 65 & 14 & 1 & 21 & 56 & 53 & 55 & 73 & 35 & 49 & 22\\
38 & 47 & 46 & 10 & 52 & 40 & 13 & 32 & 17 & 39 & 58 & 33 & 56 & 78\\
70 & 37 & 32 & 40 & 59 & 59 & 33 & 60 & 15 & 72 & 44 & 1 & 37 & 46\\
73 & 68 & 6 & 45 & 59 & 34 & 73 & 57 & 36 & 12 & 2 & 80 & 9 & 37\\
56 & 18 & 66 & 46 & 2 & 40 & 53 & 77 & 0 & 36 & 13 & 4 & 73 & 2\\
18 & 29 & 9 & 19 & 23 & 35 & 9 & 75 & 36 & 0 & 4 & 17 & 70 & 57\\
54 & 78 & 32 & 59 & 21 & 77 & 20 & 3 & 25 & 11 & 64 & 15 & 58 & 14\\
39 & 49 & 45 & 21 & 77 & 15 & 80 & 4 & 11 & 6 & 63 & 47 & 80 & 70\\
72 & 17 & 53 & 54 & 41 & 37 & 21 & 48 & 6 & 41 & 68 & 22 & 58 & 37\\
56 & 55 & 71 & 42 & 38 & 77 & 66 & 24 & 9 & 16 & 56 & 35 & 5 & 2
\end{array}\right]
\]
}

Direct computation gives $G\bar G^{\mathsf T}=0$, and since $G$ has full row rank, it generates a Hermitian self-dual code. If the restriction to any $h+1$ columns has row rank $h$, every nonzero codeword has at most $h$ zero positions, and hence distance at least $h$. The exact finite-field elimination results are
\begin{center}
\begin{tabular}{rrrrr}
\toprule $h$&Total $h+1$-subsets&Deficient&Total $h$-subsets&Deficient\\\midrule
12&2496144&0&2704156&43282\\
14&37442160&0&40116600&400046\\
\bottomrule
\end{tabular}
\end{center}
The nonzero entries in the last column show that the minimum distance equals $h$, below the MDS distance $h+1$; thus neither Hermitian self-dual code is MDS. The verification for the fourteen-row generator matrix enumerates column subsets recursively by lexicographic prefixes; once full rank is attained, every extension retains full rank and is counted by binomial coefficients. This is exhaustive rather than sampled verification. Lemma~\ref{lem:stab} and single-party partial trace then give $r_{23}(7)\le7,r_{27}(9)\le9$. The fixed programs are \texttt{AME23\_91.cpp} and \allowbreak\texttt{AME27\_153.cpp}.
\end{proof}

\subsection{Finite verification methods}\label{app:inputs}
The verification programs first check symmetry, the zero diagonal and the element ranges of graph matrices, and then perform finite-field elimination on the relevant adjacency submatrices. For orbit compression, each permutation is checked to satisfy $B_{ij}=B_{\pi(i),\pi(j)}$, ensuring that the corresponding submatrix ranks are invariant; the total coverage is checked against $\binom nk$. Reconstruction by a matrix search is unnecessary. The three double-circulant graphs have 14938, 29624 and 104468 orbit representatives, respectively; the accompanying row-minor certificates can be verified independently. The reproduction script for the original programs extracts the directories \texttt{ame21\_77\_91}, \texttt{explicit/graph\_and\_mds}, \texttt{other}, and \texttt{ame21\_rank64}. The binary weight enumeration has a separate program.

The fifteen- and seventeen-party graph matrices and stabilizer data are all given in the appendices. To verify matrix ranks over a finite field, scan the columns from left to right, select the first available nonzero pivot, normalize the pivot row, and eliminate the remaining rows until no pivot remains. The number of pivots gives the rank. Party subsets are enumerated lexicographically, recording counts and subsets that fail the conditions. For curve divisors, enumerate rational points over $\F_{s^2}$ and $\sigma^2$-orbits of points over $\F_{s^4}$ that are not rational over $\F_{s^2}$, and then verify by quotient projections, fiber removal, and evaluations with multiplicities as described in Appendix~\ref{app:curve}. All computations use exact finite-field operations without floating-point thresholds.

Table~\ref{tab:certmap} identifies the main certificate groups. The accompanying \texttt{rank\_bounds\_63.csv} expands the first four groups to all individual pairs; paths refer to files extracted by the original or the ten-source verifier. A fixed certificate verifies the stated mathematical bound, not its priority.
\begin{table}[H]\centering\small
\caption{Correspondence between statements and fixed verification sources.}\label{tab:certmap}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.27\linewidth}>{\raggedright\arraybackslash}p{0.67\linewidth}@{}}
\toprule
Statement or rank-bound group & Certificate directory or source file\\\midrule
Lemma~\ref{lem:lowfamilies}, graph cases & \texttt{explicit/graph\_and\_mds}, \texttt{ame21\_77\_91}\\
Lemma~\ref{lem:lowfamilies}, plane quartics & \texttt{AME\_23\_104}, \texttt{AME\_25\_117}, \texttt{AME\_23\_31\_quartics}\\
Lemma~\ref{lem:lowfamilies}, other original curve cases & Sources under \texttt{anc/curve\_certificates}\\
Lemma~\ref{lem:lowfamilies}, 19 additional pairs & Ten C++ sources extracted by \texttt{AME\_V20\_verify\_new19.py}\\
Lemmas~\ref{lem:15_graphs}, \ref{lem:15_ranks} and Theorem~\ref{thm:15} & \texttt{ame15\_71\_209}, \texttt{ame15\_60\_84}, \texttt{new/verify\_15.py}\\
Lemma~\ref{lem:17_ranks} and Theorems~\ref{thm:points}, \ref{thm:17} & \texttt{ame17\_168}, \texttt{explicit/tail}, \texttt{other}, \texttt{ame21\_rank64}, \texttt{AME\_V14\_tail\_check.cpp}, \texttt{new/verify\_17.py}, \texttt{new/verify\_parents.py}\\
\bottomrule
\end{tabular}
\end{table}

The earlier public verification record in Ref.~\cite{archive} lists the following two scripts
\begin{quote}\small
\href{https://github.com/GeXi-hub/ame-constructions-and-bounds-public/blob/9792f65730ec763740dd7d4c3f456dbdca104b17/docs/AME_V21_verify_original_public.py}{\texttt{AME\_V21\_verify\_original\_public.py}}\\
SHA-256: \nolinkurl{d90131b89df2edcdc39aa1cfb82bdbabed367a31877ad4c635ded82ecc3876fb}\\[3pt]
\href{https://github.com/GeXi-hub/ame-constructions-and-bounds-public/blob/9792f65730ec763740dd7d4c3f456dbdca104b17/docs/AME_V20_verify_new19.py}{\texttt{AME\_V20\_verify\_new19.py}}\\
SHA-256: \nolinkurl{dd505bf8c03e65c4acc7cdb6afcbdca6e88cea82de6828d0f67dda8cc058f4cb}
\end{quote}
The first is the public reproduction variant of the original verification script. It preserves the computational sources and fixed numerical inputs, with only one repeated later-stage verification program modified to read the same fixed input instead of embedding a copy of its rows. It also reproduces the three fixed fifteen- and seventeen-party certificates already present in the original verification package. The external file \href{https://github.com/palashpandya/ame-constructions-composite/blob/8722f82c713459c153dd749ac15cebacc3dc098c/supplement/odd-ame/Six216.txt}{\texttt{Six216.txt}} from~\cite{Pgit} is pinned by the following SHA-256 digest
\begin{quote}\small
\nolinkurl{cd312beacc3defd7b1a0c436ce0e6e06c313c5afefaf64a8eb5f8aea62c2eb10}.
\end{quote}
The program checks this digest and reconstructs and checks the original hashes of \texttt{G3.txt} and \texttt{Q3.txt}. The second script is byte-for-byte the preceding version's ten-source verifier for the 19 additional rank bounds: the two direct codes (Appendix~\ref{app:newcodes}), fifteen odd-characteristic curve bounds (Table~\ref{tab:newodddata}), and two characteristic-two curve bounds (Appendix~\ref{app:newbinary}).

With Python 3.9 or later, Bash, and GNU C++ with C++17 and C++20 support, run the following with assertions enabled:
\begin{verbatim}
python3 AME_V21_verify_original_public.py --fetch-upstream
python3 AME_V20_verify_new19.py
\end{verbatim}
For an offline replay, obtain the pinned input once and replace \texttt{--fetch-upstream} by \texttt{--six216 /path/to/Six216.txt}. The computations require neither network access nor random search. Some enumerations require substantial memory. See the \href{https://github.com/GeXi-hub/ame-constructions-and-bounds-public/blob/9792f65730ec763740dd7d4c3f456dbdca104b17/docs/ame-v21-verification.md}{reproduction instructions} and \href{https://github.com/GeXi-hub/ame-constructions-and-bounds-public/blob/9792f65730ec763740dd7d4c3f456dbdca104b17/docs/ame-v21-verification-sha256.txt}{SHA-256 manifest}. The \href{https://github.com/GeXi-hub/ame-constructions-and-bounds-public/blob/9792f65730ec763740dd7d4c3f456dbdca104b17/docs/ame-v21-verification-replay.log}{archived replay log} records successful runs of both scripts. To reproduce the original construction checks, unpack the accompanying offline package and execute \texttt{bash run\_baseline.sh} (which extracts the earlier verification archive and invokes its \texttt{run\_all.sh}). The fixed constructions added since that archive and the joint literature comparisons are reproduced by \texttt{bash run\_new.sh}. The former command replays the original archived script \texttt{AME\_V20\_verify\_original.py} (which embeds the fixed input), the ten-source script, and the additional fifteen-party and arithmetic checks. It also replays the public V21 wrapper, retrieved from the fixed commit and verified byte-for-byte by SHA-256, using the copy of the pinned input extracted from the original archive. Both its digest and the input digest agree with the published values. The public wrapper and the other scripts completed with exit code zero in the archived full offline replay. The current verification package preserves recent and historical logs, unchanged sources, and supplementary manuscript checks. Digests and replay logs identify precisely what was run. Finite computations certify the specified instances and supplement the analytic proofs; they do not establish priority across the entire literature.

\section{Verification of related known seventeen-party constructions}\label{app:17}
\subsection{Verification of known uniform-state rank bounds}\label{app:tailrank}
\begin{applemma}\label{lem:known_ranks}
The bounds $r_{17}(2)\le64$ and $r_{17}(6)\le216$ from~\cite{P} can be independently verified using the following fixed matrices.
\end{applemma}
\begin{proof}

The fixed matrices are given in Appendix~\ref{app:17data}; their source is~\cite{Pgit}.

Each row consists of seventeen shift coordinates followed by seventeen phase coordinates. The first eleven rows of the binary encoding and the first fourteen rows of the ternary encoding generate the respective stabilizers. Denote their projector images by $U,W$. The stabilizer representation in the proof of Lemma~\ref{lem:17_ranks} and the independent, symplectically orthogonal basic rows give
\[
 \dim U=2^{17-11}=64,\qquad \dim W=3^{17-14}=27.
\]
The six appended binary rows give three pairs of Hermitian involutions $(X_r,Z_r)$, $0\le r\le2$, anticommuting within a pair and commuting between pairs. The two appended ternary rows give two commuting logical operators of order three. The logical operators of each encoding commute with its stabilizer, and the two sets of rows including their additional rows are independently verified to be linearly independent. These statements follow by checking symplectic products and elimination. Every nonidentity product of the two order-three logical operators is traceless on $W$ because its label is outside the row space of the basic stabilizer. Consequently the nine joint spectral projectors each have trace $27/9=3$; denote them by $F_0,\ldots,F_8$ in any fixed order. Put
\[
 \theta_{rj}=\frac{2\pi\,2^rj}{9},\qquad
 H_j=\prod_{r=0}^{2}\frac{I_U+\cos\theta_{rj}\,Z_r+\sin\theta_{rj}\,X_r}{2},
 \qquad
 \rho_6=\frac{1}{216}\sum_{j=0}^{8} H_j\otimes F_j .
\]
The factors are commuting projectors. Upon expansion, every term other than the identity is traceless on $U$, so $\tr H_j=64/8=8$. By the orthogonality of $F_j$, $\rho_6$ is a normalized projector of rank $9\cdot8\cdot3=216$. The frequency of any nonidentity binary term is $\sum_{r=0}^{2}\epsilon_r2^r$, where $\epsilon_r\in\{0,\pm1\}$, not all zero. The largest nonzero power of two exceeds the sum of all smaller powers, so the absolute value of the frequency lies between one and seven. The sum over the nine points therefore cancels these terms. Since $\tr H_j=8$ and $\tr F_j=3$, the two encoding-system reductions are $I_U/64$ and $I_W/27$.

Fix an eight-element set $T$ and restrict all rows to $T^c$. The basic stabilizer rows on the two sides always have ranks eleven and fourteen, respectively, so both encoding-system reductions are eight-uniform. The binary reduction gives $r_{17}(2)\le64$. Each genuine mixed term uses at most one operator from each pair in the binary encoding and a nontrivial combination of appended rows in the ternary encoding. If it is supported on $T$, the restriction of the full sixteen-row ternary matrix must be rank deficient, and at least one fourteen-row binary extension obtained by choosing one row from each pair must also be rank deficient. Checking all $\binom{17}{8}=24310$ subsets finds 175 deficient ternary restrictions. Index the choices by $z=\sum_r z_r2^r$, with $z_r=0,1$ choosing the first and second rows of the pair, respectively. The deficiency counts for the eight binary extensions are
\[
 (884,806,1200,984,1084,856,1088,1058).
\]
Each set of deficient binary restrictions has empty intersection with the set of deficient ternary restrictions, so all mixed terms vanish under partial trace. By the partial-trace criterion using the Weyl operator basis, every eight-party reduction is maximally mixed. Thus $r_{17}(6)\le216$. The finite-field elimination used in this proof can be reproduced by the independent program \texttt{AME\_V14\_tail\_check.cpp}.
\end{proof}

\subsection{Circulant graph parent states and the eight-dimensional pure state}\label{app:mother17}
\begin{applemma}\label{lem:known_mothers}
The states $\AME(17,8)$, $\AME(18,5)$, and $\AME(18,7)$ are known; we give independent circulant graph constructions and their verification.
\end{applemma}
\begin{proof}

For the known seventeen-party pure state of local dimension eight and the eighteen-party parent states of local dimensions five and seven~\cite{Ball,P,Pgit,CT}, we provide the following circulant graph certificates. For the symmetric circulant matrix of order seventeen over $\F_8$, the entries at circular distance $0,\ldots,8$ are $(0,3,6,1,3,1,6,6,6)$. The adjacency submatrix for every eight-element subset has rank eight, giving $r_{17}(8)=1$.

Over $\F_5,\F_7$, take symmetric circulant graphs of order eighteen with first rows, respectively,\[\begin{aligned}c_5&=(0,1,2,1,3,4,2,4,2,1,2,4,2,4,3,1,2,1),\\c_7&=(0,1,4,6,4,6,1,4,1,2,1,4,1,6,4,6,4,1).\end{aligned}\] Each graph has 48620 nine-element subsets; all corresponding adjacency submatrices are invertible. The graph-state rank criterion gives $\AME(18,5)$ and $\AME(18,7)$.
\end{proof}

\subsection{Fixed matrices for seventeen parties}\label{app:17data}
We give all fixed matrices used in Lemmas~\ref{lem:17_ranks} and~\ref{lem:known_ranks}. Each binary or ternary row consists of seventeen shift coordinates $x$ followed by seventeen phase coordinates $z$; vertical lines only mark blocks. The first eleven rows of $A_2$ are the basic stabilizer rows and the remaining six form three pairs of logical rows. The basic ternary matrix $G_3$ and the additional matrix $Q_3$ also give the known rank bound in local dimension six.
\Needspace{252pt}

{\small\setlength{\arraycolsep}{2.5pt}\renewcommand{\arraystretch}{1.08}
\[
A_2=\left[\begin{array}{@{}*{17}{r}|*{17}{r}@{}}
1 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 1 & 1 & 1 & 1 & 1 & 0 & 0 & 0 & 1 & 0 & 0 & 1 & 1 & 1 & 0 & 0 & 1 & 0 & 0 & 0 & 1 & 1\\
0 & 1 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 1 & 0 & 0 & 1 & 1 & 1 & 1 & 1 & 0 & 0 & 1 & 0 & 0 & 0 & 1 & 1 & 0 & 0 & 1 & 1 & 0 & 0 & 1 & 1 & 0\\
1 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 1 & 1 & 1 & 1 & 1 & 0 & 1 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 1 & 1 & 1 & 0 & 1 & 1 & 0 & 0\\
0 & 0 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 0 & 0 & 0 & 1 & 1 & 1 & 1 & 1 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 1 & 1 & 1 & 1 & 0 & 0 & 0\\
0 & 1 & 0 & 1 & 1 & 0 & 1 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 1 & 1 & 1 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0\\
0 & 0 & 1 & 0 & 0 & 1 & 1 & 0 & 0 & 1 & 0 & 0 & 1 & 1 & 0 & 1 & 1 & 1 & 0 & 1 & 1 & 0 & 1 & 0 & 1 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0\\
1 & 1 & 1 & 1 & 0 & 0 & 1 & 0 & 1 & 0 & 0 & 0 & 1 & 1 & 1 & 1 & 0 & 0 & 1 & 0 & 1 & 0 & 0 & 0 & 1 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
0 & 1 & 0 & 1 & 1 & 1 & 1 & 1 & 0 & 0 & 0 & 0 & 1 & 0 & 1 & 0 & 0 & 1 & 0 & 0 & 1 & 1 & 1 & 0 & 1 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
1 & 0 & 0 & 1 & 0 & 1 & 0 & 0 & 1 & 0 & 1 & 0 & 1 & 1 & 0 & 0 & 0 & 1 & 0 & 1 & 1 & 1 & 1 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
0 & 0 & 1 & 0 & 1 & 1 & 0 & 1 & 0 & 1 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 1 & 1 & 1 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
0 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 1 & 1 & 1 & 1 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 1 & 1 & 1 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
0 & 0 & 1 & 1 & 1 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 1\\
1 & 1 & 0 & 1 & 0 & 0 & 0 & 1 & 0 & 0 & 1 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 1 & 1 & 1 & 0\\
1 & 0 & 0 & 1 & 1 & 0 & 0 & 1 & 1 & 0 & 1 & 0 & 0 & 0 & 0 & 1 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 1 & 1 & 1\\
0 & 0 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0\\
0 & 1 & 0 & 1 & 0 & 1 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 1 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 1 & 1 & 0\\
0 & 1 & 1 & 1 & 0 & 0 & 0 & 1 & 0 & 1 & 0 & 1 & 1 & 1 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 0 & 1 & 0 & 0
\end{array}\right]
\]
}
\Needspace{216pt}

{\small\setlength{\arraycolsep}{2.5pt}\renewcommand{\arraystretch}{1.08}
\[
G_3=\left[\begin{array}{@{}*{17}{r}|*{17}{r}@{}}
1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 1 & 2 & 2 & 2 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 2 & 1 & 1 & 1 & 1 & 1 & 0 & 1 & 2\\
0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 1 & 0 & 0 & 1 & 2 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 2 & 0 & 2 & 1 & 1 & 0 & 1 & 2 & 1 & 0\\
0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 2 & 2 & 1 & 1 & 1 & 2 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 2 & 0 & 0 & 2 & 0 & 2 & 2 & 2 & 0 & 0\\
0 & 0 & 0 & 1 & 0 & 0 & 0 & 1 & 2 & 2 & 1 & 2 & 1 & 1 & 1 & 2 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 2 & 2 & 2 & 2 & 2 & 2 & 2 & 2\\
0 & 0 & 0 & 0 & 1 & 0 & 0 & 2 & 1 & 1 & 1 & 0 & 0 & 2 & 0 & 0 & 2 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 2 & 0 & 2 & 0 & 2 & 0 & 1 & 0 & 1\\
0 & 0 & 0 & 0 & 0 & 1 & 0 & 1 & 1 & 0 & 1 & 2 & 2 & 1 & 2 & 2 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 2 & 2 & 2 & 0 & 1 & 1 & 1 & 0 & 0 & 0\\
0 & 0 & 0 & 0 & 0 & 0 & 1 & 2 & 2 & 0 & 1 & 0 & 2 & 1 & 2 & 1 & 2 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 2 & 0 & 2 & 0 & 1 & 0 & 2 & 0 & 1 & 2\\
0 & 0 & 0 & 0 & 0 & 0 & 0 & 2 & 1 & 2 & 2 & 2 & 2 & 2 & 0 & 2 & 1 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 1 & 2 & 2 & 2 & 0\\
0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 1 & 2 & 2 & 0 & 2 & 1 & 2 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 1 & 0 & 0 & 1 & 2\\
0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 1 & 0 & 1 & 1 & 1 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 2 & 2 & 1 & 1 & 1 & 2 & 1\\
0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 1 & 2 & 2 & 1 & 2 & 1 & 1 & 1 & 2 & 0\\
0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 2 & 0 & 2 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 2 & 1 & 1 & 1 & 0 & 0 & 2 & 0 & 0 & 2\\
0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 1 & 0 & 2 & 2 & 2 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 1 & 1 & 0 & 1 & 2 & 2 & 1 & 2 & 2 & 0\\
0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 1 & 0 & 2 & 0 & 1 & 0 & 2 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 2 & 2 & 0 & 1 & 0 & 2 & 1 & 2 & 1 & 2
\end{array}\right]
\]
}
\Needspace{72pt}

{\small\setlength{\arraycolsep}{2.5pt}\renewcommand{\arraystretch}{1.08}
\[
Q_3=\left[\begin{array}{@{}*{17}{r}|*{17}{r}@{}}
1 & 2 & 2 & 1 & 0 & 2 & 2 & 1 & 0 & 0 & 1 & 2 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1\\
2 & 1 & 0 & 2 & 2 & 1 & 0 & 0 & 1 & 0 & 2 & 0 & 1 & 2 & 0 & 2 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0
\end{array}\right]
\]
}
\Needspace{96pt}

{\small\setlength{\arraycolsep}{2.5pt}\renewcommand{\arraystretch}{1.08}
\[
H_3=\left[\begin{array}{@{}*{17}{r}|*{17}{r}@{}}
1 & 1 & 0 & 0 & 0 & 2 & 0 & 1 & 0 & 1 & 2 & 1 & 2 & 2 & 1 & 0 & 0 & 0 & 2 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
1 & 1 & 2 & 0 & 0 & 2 & 1 & 1 & 1 & 2 & 2 & 0 & 0 & 1 & 0 & 1 & 0 & 0 & 1 & 2 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
2 & 2 & 0 & 1 & 1 & 0 & 0 & 0 & 1 & 1 & 2 & 0 & 1 & 1 & 0 & 0 & 1 & 0 & 2 & 2 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
2 & 2 & 1 & 0 & 1 & 2 & 2 & 0 & 2 & 1 & 2 & 1 & 2 & 0 & 0 & 0 & 0 & 1 & 2 & 2 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0
\end{array}\right]
\]
}
The four-dimensional encoding uses binary coordinates. Each row is divided into four blocks $x_1,x_2,z_1,z_2$ of seventeen coordinates each. For readability, split $G_4$ into left and right 34-column matrices:
\[
G_4=[G_4^{(x)}\mid G_4^{(z)}].
\]
Both $G_4^{(x)}$ and $G_4^{(z)}$ have 30 rows; the first and last fifteen rows of each are displayed separately and stacked vertically below.
\Needspace{216pt}

{\small\setlength{\arraycolsep}{2.5pt}\renewcommand{\arraystretch}{1.08}
\[
G_{4,1}^{(x)}=\left[\begin{array}{@{}*{17}{r}|*{17}{r}@{}}
1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1\\
0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1\\
0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0\\
0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1\\
0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0\\
0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0\\
0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1\\
0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1\\
0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0
\end{array}\right]
\]
}
\Needspace{216pt}

{\small\setlength{\arraycolsep}{2.5pt}\renewcommand{\arraystretch}{1.08}
\[
G_{4,2}^{(x)}=\left[\begin{array}{@{}*{17}{r}|*{17}{r}@{}}
0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0\\
0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0\\
0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1\\
0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0\\
0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 1 & 1\\
0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 1 & 0\\
0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 1\\
0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 1 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 1 & 1\\
0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0\\
0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 1 & 0\\
0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0\\
0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 1 & 1
\end{array}\right]
\]
}
\[G_4^{(x)}=\begin{bmatrix}G_{4,1}^{(x)}\\G_{4,2}^{(x)}\end{bmatrix}.\]
\Needspace{216pt}

{\small\setlength{\arraycolsep}{2.5pt}\renewcommand{\arraystretch}{1.08}
\[
G_{4,1}^{(z)}=\left[\begin{array}{@{}*{17}{r}|*{17}{r}@{}}
0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 1 & 1 & 0 & 0 & 0 & 0 & 1 & 0 & 1 & 1 & 0 & 1 & 0 & 0 & 0 & 1 & 1 & 0 & 0 & 1 & 0 & 0\\
0 & 1 & 0 & 1 & 1 & 0 & 1 & 0 & 0 & 0 & 1 & 1 & 0 & 0 & 1 & 0 & 0 & 0 & 1 & 0 & 1 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 1 & 1 & 1 & 1 & 0 & 0\\
0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 1 & 1 & 0 & 0 & 1 & 0 & 1 & 0 & 1 & 1 & 0 & 1 & 0 & 0 & 0 & 1 & 1 & 0 & 0 & 1 & 1\\
1 & 0 & 1 & 0 & 1 & 1 & 0 & 1 & 0 & 0 & 0 & 1 & 1 & 0 & 0 & 1 & 1 & 1 & 0 & 1 & 0 & 1 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 1 & 1 & 1 & 1 & 1\\
1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 1 & 1 & 0 & 0 & 1 & 0 & 1 & 0 & 1 & 1 & 0 & 1 & 0 & 0 & 0 & 1 & 1 & 0 & 1 & 1\\
0 & 1 & 0 & 1 & 0 & 1 & 1 & 0 & 1 & 0 & 0 & 0 & 1 & 1 & 0 & 1 & 1 & 1 & 1 & 0 & 1 & 0 & 1 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 1 & 1 & 0 & 1\\
1 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 1 & 0 & 1 & 0 & 1 & 1 & 0 & 1 & 0 & 0 & 0 & 1 & 1 & 1 & 0\\
0 & 0 & 1 & 0 & 1 & 0 & 1 & 1 & 0 & 1 & 0 & 0 & 0 & 1 & 1 & 1 & 0 & 1 & 1 & 1 & 0 & 1 & 0 & 1 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 1 & 0 & 0\\
0 & 1 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 1 & 0 & 1 & 0 & 1 & 1 & 0 & 1 & 0 & 0 & 0 & 1 & 1 & 1\\
1 & 0 & 0 & 1 & 0 & 1 & 0 & 1 & 1 & 0 & 1 & 0 & 0 & 0 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 0 & 1 & 0 & 1 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 1 & 1\\
0 & 0 & 1 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 1 & 1 & 0 & 0 & 1 & 0 & 1 & 0 & 1 & 1 & 0 & 1 & 0 & 0 & 0 & 0 & 1\\
1 & 1 & 0 & 0 & 1 & 0 & 1 & 0 & 1 & 1 & 0 & 1 & 0 & 0 & 0 & 0 & 1 & 1 & 1 & 1 & 1 & 1 & 0 & 1 & 0 & 1 & 1 & 0 & 1 & 0 & 1 & 0 & 0 & 1\\
0 & 0 & 0 & 1 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 1 & 1 & 0 & 0 & 1 & 0 & 1 & 0 & 1 & 1 & 0 & 1 & 0 & 0 & 1 & 0\\
0 & 1 & 1 & 0 & 0 & 1 & 0 & 1 & 0 & 1 & 1 & 0 & 1 & 0 & 0 & 1 & 0 & 0 & 1 & 1 & 1 & 1 & 1 & 0 & 1 & 0 & 1 & 1 & 0 & 1 & 0 & 1 & 1 & 0\\
1 & 0 & 0 & 0 & 1 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 1 & 1 & 0 & 0 & 1 & 0 & 1 & 0 & 1 & 1 & 0 & 1 & 0 & 1 & 1
\end{array}\right]
\]
}
\Needspace{216pt}

{\small\setlength{\arraycolsep}{2.5pt}\renewcommand{\arraystretch}{1.08}
\[
G_{4,2}^{(z)}=\left[\begin{array}{@{}*{17}{r}|*{17}{r}@{}}
0 & 0 & 1 & 1 & 0 & 0 & 1 & 0 & 1 & 0 & 1 & 1 & 0 & 1 & 0 & 1 & 1 & 1 & 0 & 1 & 1 & 1 & 1 & 1 & 0 & 1 & 0 & 1 & 1 & 0 & 1 & 0 & 0 & 1\\
0 & 1 & 0 & 0 & 0 & 1 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 0 & 1 & 1 & 0 & 0 & 1 & 0 & 1 & 0 & 1 & 1 & 0 & 1 & 1 & 1\\
0 & 0 & 0 & 1 & 1 & 0 & 0 & 1 & 0 & 1 & 0 & 1 & 1 & 0 & 1 & 1 & 1 & 0 & 1 & 0 & 1 & 1 & 1 & 1 & 1 & 0 & 1 & 0 & 1 & 1 & 0 & 1 & 0 & 1\\
0 & 0 & 1 & 0 & 0 & 0 & 1 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 1 & 1 & 0 & 0 & 1 & 0 & 1 & 0 & 1 & 1 & 0 & 1 & 0\\
1 & 0 & 0 & 0 & 1 & 1 & 0 & 0 & 1 & 0 & 1 & 0 & 1 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 1 & 1 & 1 & 1 & 0 & 1 & 0 & 1 & 1 & 0 & 1 & 0\\
0 & 0 & 0 & 1 & 0 & 0 & 0 & 1 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 1 & 1 & 0 & 0 & 1 & 0 & 1 & 0 & 1 & 1 & 0 & 1\\
0 & 1 & 0 & 0 & 0 & 1 & 1 & 0 & 0 & 1 & 0 & 1 & 0 & 1 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 1 & 1 & 1 & 1 & 0 & 1 & 0 & 1 & 1 & 0 & 1\\
0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 1 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 1 & 0 & 0 & 0 & 1 & 1 & 0 & 0 & 1 & 0 & 1 & 0 & 1 & 1 & 1\\
1 & 0 & 1 & 0 & 0 & 0 & 1 & 1 & 0 & 0 & 1 & 0 & 1 & 0 & 1 & 1 & 1 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 1 & 1 & 1 & 1 & 0 & 1 & 0 & 1 & 1 & 1\\
0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 1 & 1 & 0 & 0 & 0 & 0 & 1 & 0 & 1 & 1 & 0 & 1 & 0 & 0 & 0 & 1 & 1 & 0 & 0 & 1 & 0 & 1 & 0 & 1 & 0\\
1 & 1 & 0 & 1 & 0 & 0 & 0 & 1 & 1 & 0 & 0 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 1 & 1 & 1 & 1 & 0 & 1 & 0 & 0 & 0\\
0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 1 & 1 & 0 & 0 & 0 & 1 & 0 & 0 & 1 & 1 & 0 & 1 & 0 & 0 & 0 & 1 & 1 & 0 & 0 & 1 & 0 & 1 & 1 & 1\\
0 & 1 & 1 & 0 & 1 & 0 & 0 & 0 & 1 & 1 & 0 & 0 & 1 & 0 & 1 & 1 & 1 & 0 & 1 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 1 & 1 & 1 & 1 & 0 & 1 & 0 & 1\\
0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 0 & 0 & 0 & 1 & 1 & 0 & 0 & 0 & 0 & 1 & 0 & 1 & 1 & 0 & 1 & 0 & 0 & 0 & 1 & 1 & 0 & 0 & 1 & 0 & 1 & 1\\
1 & 0 & 1 & 1 & 0 & 1 & 0 & 0 & 0 & 1 & 1 & 0 & 0 & 1 & 0 & 1 & 1 & 1 & 0 & 1 & 1 & 0 & 1 & 0 & 1 & 0 & 1 & 1 & 1 & 1 & 1 & 0 & 1 & 1
\end{array}\right]
\]
}
\[G_4^{(z)}=\begin{bmatrix}G_{4,1}^{(z)}\\G_{4,2}^{(z)}\end{bmatrix}.\]

The additional matrix $K_4$ for the rank-60 construction in local dimension 12 consists of the following five rows. Each row is divided into four blocks of length seventeen, corresponding to $x_1,x_2,z_1,z_2$:
{\small\setlength{\arraycolsep}{3pt}
\[
 K_4=\begin{array}{cccc}
\mathtt{01110110010001111}&\mathtt{00010110110010010}&\mathtt{10010000000000000}&\mathtt{00000000000000000}\\
\mathtt{01110110010001111}&\mathtt{10100000000100111}&\mathtt{10010000000000000}&\mathtt{00000000000000000}\\
\mathtt{01000100100110100}&\mathtt{00000001010001011}&\mathtt{00001000000000000}&\mathtt{00000000000000000}\\
\mathtt{10000100000001110}&\mathtt{10100001010101100}&\mathtt{10011000000000000}&\mathtt{00000000000000000}\\
\mathtt{10000111111111000}&\mathtt{01011111111101111}&\mathtt{00011000000000000}&\mathtt{00000000000000000}
 \end{array}.
\]
}
The Weyl operators corresponding to the first four rows are $Z_1,\ldots,Z_4$, and the fifth row corresponds to $X_4$. The verification program checks their linear independence, symplectic orthogonality to the basic matrix, symplectic products among the additional rows, and the ranks on all 24310 complements of eight-element sets.

\section{Additional comparisons and provenance of rank bounds}\label{app:coverage}
Table~\ref{tab:families} gives 63 distinct rank-bound pairs $(N,s)$; the corresponding AME existence families may overlap. These bounds agree with the 63 records in the fixed public index~\cite{rankarchive}. According to the registration status in our index on December 25, 2026, the 44 earlier bounds comprise 40 previously registered records and four recovered historical records; the remaining 19 comprise 17 newly registered records and two improvements of bounds previously recorded by our group ($(23,7)$ and $(31,11)$). This classification describes the history of our public records, not independent priority in the literature. The corresponding AME existence families are consequences of combining Theorem 1 of~\cite{P} with these rank bounds, rather than 63 independent new construction methods. The certificates, registration status, and literature comparisons for each pair are given in the accompanying \texttt{rank63\_attribution\_V34.csv}. For example, $\AME(21,91)$, $\AME(21,104)$, $\AME(21,117)$, and $\AME(23,153)$ are instances of Theorem~\ref{thm:families}, not independent results.

A pure quantum MDS code $[[N,1,(N+1)/2]]_s$ would also give a corresponding uniform-state rank bound. Neither these direct QMDS parameters nor the even-length AME parent parameters $[[N+1,0,(N+3)/2]]_s$ for the 63 pairs occur in Theorem 1.1(d,e) of~\cite{McG} (parts (a)--(c) are special cases). The broader construction in Theorem 9.1 and Section 9.1 of~\cite{McG}, with $s=p^e$ and evaluation dimension $k$, requires $k\le (s^2-1)/(p+1)+1$ and length $n\ge(p+1)(k-1)+2$ for $k\ge p$ within that range. Every direct target $(n,k)=(N,(N-1)/2)$ and even-length target $(n,k)=(N+1,(N+1)/2)$ has $k\ge p$ and exceeds the allowed dimension or violates the length bound. The tables in Sections 10 and 11 of~\cite{McG} likewise do not attain the required distances at the relevant lengths for $s=8,9$. The QMDS family in Theorem 4 of~\cite{CL}, with $n=ts$, odd prime-power $s$, $t\mid(s-1)$ and $1\le k\le\lfloor(s+n-1)/(s+1)\rfloor$, contains neither set of targets; its quantum-code parameters were already known, as noted in~\cite{CL}. The Hermitian hull constructions in Theorems 2 and 3 of~\cite{CL} specify hull dimensions at most $k-1$, not self-duality. These are comparisons with particular constructions, not a general exclusion of other quantum codes.

For the even-length self-dual stabilizer codes used here, distance $(N+1)/2$ suffices. A recheck of 28 distance records in the Grassl code tables~\cite{CT} on December 27, 2026, found that four of the 63 parameter pairs lie within the displayed range of local dimensions and that none of the displayed lower bounds reaches the required distance. In particular, our $[24,12,12]_{49}$ code improves the displayed lower bound for $[[24,0]]_7$, but does not give a 24-party AME state. A contemporaneous recheck of the AME table~\cite{tableAME} found no affirmative pure-state entry in the 24 cells for $(N,s)$ and $(N+1,s)$ associated with 12 of these parameter pairs. The table also marks $(16,10),(17,10),(18,10)$ as existing with stabilizer constructions, citing only~\cite{HZ}. Theorem 1 of that work applies only to odd prime powers; Section S10 of the supplementary material lists the additional ten-dimensional examples $\AME(9,10)$ and $\AME(11,10)$ from other public sources and mentions the known $\AME(4,10)$, but does not give ten-dimensional constructions for the three party numbers above. Under the generalized Weyl--Heisenberg stabilizer convention based on the cyclic group $\mathbb Z_d$ that is adopted in that section for composite dimensions, Theorem 2 of~\cite{Cha} requires a ten-dimensional stabilizer AME state to have an AME factor of local dimension two, while Eq. (8) of~\cite{HGS} rules out binary AME states for these party numbers. Thus the three stabilizer labels cannot serve as evidence for ordinary existence; the existence of ordinary AME states for these three pairs remains unverified in the other sources examined. Neither insufficient distance lower bounds nor empty cells in the AME table establish nonexistence. The accompanying ledger records the detailed observations and scope of the sources.

For this revision, detailed public-table comparisons remain anchored to the fixed December 27, 2026 ledgers. On December 28, 2026, the accessible code-table scope and the OQP entry were rechecked, but neither all cells of the dynamic AME table nor the latest online Zenodo version could be independently retrieved. These limitations do not affect the mathematical constructions.

\end{document}